%% file: main.tex
\documentclass[11pt,leqno]{amsart}
\input{manuscript-style}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\cQ}{\mathcal{Q}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\ve}{\varepsilon}
\newcommand{\vt}{\vartheta}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\hX}{\hat X}
\newcommand{\hk}{\hat\kappa}
\newcommand{\tX}{\tilde X}
\newcommand{\tk}{\tilde\kappa}
\newcommand{\br}[2]{\{#1,#2\}}
\newcommand{\cl}[1]{\overline{#1}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\tp}{\mathrm{top}}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\size}{size}

\title{Meromorphic integrability of generic planar linkages with arbitrary pins}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{}
\begin{document}
\begin{abstract}
We classify planar linkages on arbitrary graphs with any fixed joints, for algebraically independent starting coordinates and masses. A connected moving part admits a complete meromorphic family, equivalently a complete rational family, up to two degrees of freedom if it is free or fixed at one point, and only up to one otherwise. From three degrees of freedom the exclusion holds for meromorphic families outside a proper algebraic subset, even with holomorphic potentials and closed holomorphic magnetic forms on any dense Zariski open configuration locus. No growth bound near the omitted set is required. A finite algebraic calculation detects the obstruction without evaluating periods. In two degrees of freedom with several fixed joints, a free linkage contributes only its energy to every meromorphic integral of a product of geodesic flows. With forces we obtain energy alone for integrals rational in velocities with meromorphic position coefficients. The proof compactifies the individual bars.
\end{abstract}
\maketitle
\tableofcontents
\medskip
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth} X r@{}}
\toprule
Setting & Conclusion & Section \\
\midrule
Every graph & Rational and meromorphic classification by moving parts & \ref{sec:space}\\
Three or more freedoms & Noncommuting returns from one rotating bar & \ref{sec:three}\\
Meromorphic integrals & An algebraic test on finitely many Taylor coefficients & \ref{sec:jets}\\
Forces in dimension at least three & Holomorphic data on an algebraic open set & \ref{sec:forcesopen}\\
Several fixed joints & The two trees and extension across infinity & \ref{sec:surface}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Results}
\paragraph{Linkages.} A \emph{linkage} is a finite graph. Its vertices are joints in $\R^k$, $k\ge2$, and its edges are bars of constant length. Some joints may be fixed. The others carry point masses $m_v>0$, and no forces act. Start from a position of the joints. The number $d$ of \emph{degrees of freedom} is the dimension of the set of positions that the linkage can reach. For a linkage without fixed joints the translations are divided out and the centre of mass is at rest. Rotations of the whole linkage count, so a single thrown bar in the plane has $d=1$.

A joint that cannot move is counted among the fixed joints. The linkage is \emph{coupled} if its moving joints are connected by bars between them. Every linkage consists of coupled parts that move independently of one another. A coupled linkage is \emph{thrown} if no bar leads to a fixed joint.

The data are \emph{generic} if the coordinates of all joints in the starting position and all masses are algebraically independent over $\Q$. The other data lie on countably many algebraic hypersurfaces, so almost all data are generic.

\paragraph{First integrals.} A first integral is \emph{rational} if it is a rational function of the coordinates and velocities of the joints, and \emph{meromorphic} if it is meromorphic on the complexified phase space, which is defined in Section \ref{sec:space}. A set of first integrals is \emph{complete} if at generic points its common level sets are isotropic, that is, the symplectic form vanishes on their tangent spaces. If $d$ independent first integrals commute pairwise, their level sets are Lagrangian, and they form a complete set. Complete sets of first integrals that do not commute are the subject of noncommutative integrability \cite{MF,Ne}.

The kinetic energy $K$ is a first integral. So is the angular momentum $\ell$ in the plane if the linkage is thrown, or if it is attached to only one fixed joint and $\ell$ is taken about this joint.

\begin{theorem}\label{thm:main}
For a coupled linkage in the plane with generic data, existence of a complete meromorphic family and of a complete rational family are equivalent. They hold if and only if one of the following holds:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] it is thrown or attached to only one fixed joint, and $d\le2$,
\item[(b)] it is attached to at least two fixed joints, and $d=1$.
\end{enumerate}
A zero-dimensional component is trivial and is omitted. In these cases $K$ is a complete set for $d=1$ and $K,\ell$ for $d=2$.
\end{theorem}

\begin{theorem}\label{thm:mero}
Let a coupled linkage in the plane have $d\ge3$ degrees of freedom at generic positions. Outside a proper algebraic subset of positions and masses there is no complete set of meromorphic first integrals.
\end{theorem}

\begin{theorem}\label{thm:forces}
Let a coupled linkage with generic data have no complete set of rational first integrals by Theorem \ref{thm:main}. Then for every potential $V$ that is a rational function of the coordinates of the joints, and any closed rational magnetic form $B$, the system $K+V$ with the twisted symplectic form has no complete set of rational first integrals. In the case of Theorem \ref{thm:mero} it has no complete set of meromorphic first integrals.
\end{theorem}
\begin{corollary}\label{cor:parts}
A linkage in the plane with generic data has a complete meromorphic family, equivalently a complete rational family, if and only if each of its coupled parts satisfies (a) or (b).
\end{corollary}

\begin{corollary}\label{cor:bodies}
Theorem \ref{thm:main} holds for linkages that consist of rigid bodies joined by pins, if the positions of the pins and the mass, the centre of mass and the moment of inertia of each body are algebraically independent over $\Q$. A pin may join several bodies.
\end{corollary}

For example, a simple connected cubic graph on $n\ge6$ vertices has independent bars by the sparsity inequalities below. Its thrown linkage has $d=n/2-2$, hence the break between integrability and non-integrability occurs between eight and ten vertices. For thrown graphs in general one computes $d$ by taking a maximal independent set of bars. For two or more fixed joints first add a complete graph on the ground. A vertex is fixed precisely when its distances to two distinct ground vertices are in the rigidity closure, since their two differentials in the vertex are independent at a generic position. Subtract the ground rank before counting the remaining constraints. This gives a polynomial decision procedure by the planar rigidity algorithm \cite{Jac}. The exclusion in dimension two with several pins follows for rational functions in Section~\ref{sec:two} and for meromorphic functions in Section~\ref{sec:surface}. The Zariski open assertion concerns $d\ge3$.
\paragraph{Special data.} The word generic cannot be omitted. Let $z_{a,j}$, $1\le a\le k'$, $1\le j\le N_a$, be vectors of constant lengths in the plane, and let the joints be the points
\[
p_{i_1\dots i_{k'}}=\sum_{a=1}^{k'}s_{a,i_a},\qquad s_{a,i}=\sum_{j\le i}z_{a,j},\qquad 0\le i_a\le N_a .
\]
This is a box of $N_1\times\dots\times N_{k'}$ parallelogram cells. If it is thrown and all masses are equal, the mixed terms in $K$ vanish after the subtraction of the centre of mass, and $K$ is a sum of $k'$ functions, one for each direction. The $a$-th function is a multiple of the energy of a thrown chain of $N_a$ bars with equal masses, which has $N_a$ degrees of freedom. So for $N_a\le2$ all these linkages are integrable. A window frame of $2\times2$ parallelograms with equal masses is integrable with four degrees of freedom, and a box of $2\times\dots\times2$ cells with $2k'$.

\paragraph{Topology.} Kozlov proved that a real analytic metric on a closed surface of genus at least two has no analytic first integral independent of the energy \cite{Koz}. Kozlov and Polekhin apply topological obstructions of this kind to chains of rods \cite{KP}. For linkages whose configuration space is a torus or a sphere such obstructions are not available. The proofs below do not use the topology of the configuration space.

In the plane we choose masses such that one joint $r$ is much heavier than the others; in a thrown linkage two joints are heavy. The heavy joint moves uniformly. The null coordinates $p^\pm=x\pm iy$ of $r$ are then linear functions $X,\kappa$ of the time. Other joints depend algebraically on $X$ and $\kappa$, and they become infinite at certain complex times. Let $d\ge3$. Then a joint $w$ can be found that turns freely about a joint $t$ of this kind, or about $r$ itself. Near a place at infinity of the configuration space the acceleration of $t$ is small, and a loop of the time round one of its poles changes the rotation of $w$ slightly. Two such loops give two symplectic maps $C_0,C_1$ close to the identity. In an integrable system the sequence $C_{j+1}=[C_j,C_{j-1}]$ would become trivial. The first terms of all $C_j$ can be computed, and none of them vanishes (Sections \ref{sec:choice} to \ref{sec:three}).

For $d=2$ and at least two fixed joints nothing turns freely. Here the bars split into two trees, one joining all joints to $r$ and the other joining them to the ground, by the theorem on unions of matroids. If the bars are short in a suitable order, all joints follow $r$ in the coordinate $p^+$ and the ground in the coordinate $p^-$. The first terms of the $C_j$ become explicit, and they do not vanish because $4$ is not a Fibonacci number (Section \ref{sec:two}).

\section{Linkages over the complex numbers}\label{sec:space}

In Sections \ref{sec:space} to \ref{sec:two} the linkages lie in a plane.

\paragraph{Null coordinates.} For a joint $v$ at the point $(x_v,y_v)$ put $p_v^+=x_v+iy_v$ and $p_v^-=x_v-iy_v$. In the complexified plane $p_v^+$ and $p_v^-$ are independent, and at real positions they are complex conjugates. For a bar $e$ between $u$ and $v$ let
\[
x_e=p_u^+-p_v^+,\qquad y_e=p_u^--p_v^-,\qquad x_ey_e=a_e ,
\]
where $a_e$ is the square of its length. The kinetic energy is given by
\begin{equation}\label{eq:K}
2K=\sum_vm_v\,\dot p_v^+\dot p_v^- .
\end{equation}

\paragraph{Redundant bars.} Take a maximal set of bars whose squared lengths have linearly independent differentials, with respect to the moving joints, at a generic position. The squared lengths of the other bars are algebraic functions of the squared lengths of these bars and of the positions of the fixed joints. So they are constant along every motion of the linkage that consists of the chosen bars alone, and the other bars can be omitted. A linkage remains coupled. Otherwise move the first of two newly separated moving parts alone. Its endpoint of a deleted connecting bar must move perpendicularly to that bar. The other endpoint has independent generic coordinates, while the velocities in the first part can be chosen over the field of its coordinates and the ground. This forces the first endpoint to be fixed. If bars lead to at least two fixed joints, this also remains true, because a rotation about one fixed joint changes the lengths of bars that lead to other fixed joints. From now on the bars are independent in this sense, bars between fixed joints are omitted, and
\begin{equation}\label{eq:d}
d=2|V\setminus F|-|E|,\qquad\text{or}\qquad d=2|V|-2-|E|\ \text{ for a thrown linkage.}
\end{equation}

\paragraph{The configuration space.} Let $V$ be the set of joints, $F$ the set of fixed joints and $E$ the set of bars. In a thrown linkage we choose a joint $o$ and describe positions relative to it, so $p_o^\pm=0$. Put $F_*=F$ if there are fixed joints and $F_*=\{o\}$ if the linkage is thrown. Let $\cQ$ be the space of all $(p_v)_{v\in V}\in(\C^2)^V$ with $x_e,y_e\ne0$ for all bars, and with $p_o=0$ in the thrown case. It is an open part of an affine space, so it is irreducible. The configuration spaces are the fibres of the map
\[
\cQ\to\C^{2|F|}\times\C^E,\qquad (p_v)\mapsto\bigl((p_f)_{f\in F},(a_e)_{e\in E}\bigr),
\]
which is dominant. We call lengths, or lengths and positions of the fixed joints, generic if the numbers on the right are algebraically independent over $\Q$. A generic position has generic lengths. For generic lengths the fibre is smooth of pure dimension $d$. It may have several components. Each component contains points of $\cQ$ whose coordinates are algebraically independent over $\Q$, because the points at which one of the countably many polynomials over $\Q$ vanishes do not cover it. Hence:

\begin{lemma}\label{lem:real}
Let an algebraic relation with rational coefficients between the coordinates $p_v^\pm$ and their derivatives along the fibres hold on one component of the configuration space for generic lengths. Then it holds on $\cQ$, in particular at all real positions where the derivatives are defined.
\end{lemma}

The \emph{phase space} $\M$ of a component $Q$ of a configuration space is the part of its tangent bundle over which $K$ is non-degenerate. It is a connected complex manifold with the symplectic form of $K$. For a thrown linkage the motion of the centre of mass is removed, so
\begin{equation}\label{eq:g}
2K=g(\dot p^+,\dot p^-),\qquad g(f,h)=\sum_vm_vf_vh_v-\frac1M\sum_vm_vf_v\sum_vm_vh_v,\qquad M=\sum_vm_v .
\end{equation}
If there are fixed joints, $g(f,h)=\sum_{v\notin F}m_vf_vh_v$. Lengths and masses may now be complex numbers. Real data give real motions inside $\M$.

\begin{lemma}\label{lem:conj}
If for one generic choice of the data one component of the configuration space has a complete set of rational first integrals, then for every generic choice of the data every component has one.
\end{lemma}
\begin{proof}
Let $m,m'$ be the masses of the two choices, $q$ a point of the first component and $q'$ a point of a given component for the second choice, such that the coordinates of $(m,q)$ are algebraically independent over $\Q$, and those of $(m',q')$ too. The isomorphism of fields $\Q(m,q)\to\Q(m',q')$ that maps the coordinates of $(m,q)$ to those of $(m',q')$ extends to an automorphism $\tau$ of $\C$. If $\tau$ is applied to all coefficients, the component through $q$ becomes the component through $q'$, its phase space, $K$ and the Poisson bracket become those of the second choice, and rational first integrals become rational first integrals. Their common level sets are still isotropic, because this is an algebraic condition.
\end{proof}

\paragraph{Counting bars.} For a set $S$ with $F_*\subset S\subset V$ let $e(S)$ be the number of bars with both ends in $S$ and
\[
d(S)=2|S\setminus F_*|-e(S) .
\]
This is the number of degrees of freedom of the linkage formed by the joints $S$ and the bars between them, with the joints of $F_*$ held. In particular $d(F_*)=0$ and $d(V)=d$. A bar between $S\setminus S'$ and $S'\setminus S$ is counted in $e(S\cup S')$ only. So
\begin{equation}\label{eq:sub}
d(S\cup S')+d(S\cap S')\le d(S)+d(S').
\end{equation}
By Laman's theorem \cite{La,Po} the bars are independent if and only if the following two bounds hold:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(i)] a set $C$ of $j\ge2$ joints, at most one of them fixed, contains at most $2j-3$ bars,
\item[(ii)] $d(S)\ge0$ for all $S\supset F_*$.
\end{enumerate}
Joints that cannot move belong to $F$, and in a thrown linkage only $o$ does not move relative to $o$. Therefore
\begin{equation}\label{eq:one}
d(S)\ge1\qquad\text{for }S\supsetneq F_* .
\end{equation}

\section{The choice of the joints}\label{sec:choice}

In this section all sets of joints contain $F_*$. Call $S$ \emph{stable} if $d(S')\ge d(S)$ for all $S'\supset S$. If $S$ is stable and $S',S''\supset S$ have $d(S')=d(S'')=d(S)$, then \eqref{eq:sub} gives $d(S'\cup S'')\le d(S)$, so equality holds. Hence there is a largest set $\cl S\supset S$ with $d(\cl S)=d(S)$, and
\begin{equation}\label{eq:closure}
d(S')\ge d(S)+1\qquad\text{for }S'\supsetneq\cl S .
\end{equation}

\begin{lemma}\label{lem:closure}
Let $S$ be stable.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] If a bar joins $t\in\cl S$ to $w\notin\cl S$, it is the only bar between $w$ and $\cl S$, and $\cl S\cup\{w\}$ is stable with $d(\cl S\cup\{w\})=d(S)+1$.
\item[(b)] Let $S\ne F_*$. At generic positions a tangent vector of the configuration space that vanishes at all joints of $S$ vanishes at all joints of $\cl S$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) If there are $j$ bars between $w$ and $\cl S$, then $d(\cl S\cup w)=d(S)+2-j$, and \eqref{eq:closure} gives $j=1$. Every set that contains $\cl S\cup w$ is strictly larger than $\cl S$, so stability follows from \eqref{eq:closure}.

(b) Let $D(S')=2|S'|-3-e(S')$ for all sets $S'\subset V$ of at least two joints, where $2|F|-3$ bars that make the ground rigid are included if $|F|\ge2$. So $D=d$ on sets that contain $F$ if $|F|\ge2$, and $D=d-1$ on sets that contain $F_*$ if $|F_*|=1$. By Laman's theorem a set of bars is independent if and only if $D\ge0$, and as in \eqref{eq:sub} $D(S'\cup S'')+D(S'\cap S'')\le D(S')+D(S'')$ if $S'\cap S''$ has at least two elements. Choose $D(S)$ additional bars between joints of $S$ that together with the bars in $S$ are independent. Let $S'\subset V$ contain $j$ of them. If $j>0$, then $|S'\cap S|\ge2$, and since $S$ is stable,
\[
D(S')\ge D(S'\cup S)-D(S)+D(S'\cap S)\ge D(S'\cap S)\ge j .
\]
So all bars together with the additional ones are independent. In $\cl S$ there are now $D(\cl S)=D(S)$ additional bars, hence $2|\cl S|-3$ independent bars, and $\cl S$ is rigid. A motion that vanishes on $S$ keeps the additional bars and two different points of $\cl S$ fixed. So it vanishes on $\cl S$.
\end{proof}

\begin{lemma}\label{lem:choice}
Let the linkage be coupled. Let $d\ge3$, or let $d=2$ and let the linkage be attached to at least two fixed joints. There is a joint $r\notin F_*$ such that $F_*\cup\{r\}$ is stable with $d(F_*\cup\{r\})=2$ and such that $T=\cl{F_*\cup\{r\}}$ is larger than $F_*\cup\{r\}$. If $d\ge3$, there is also a bar between a joint $t\in T\setminus F_*$ and a joint $w\notin T$, and $r$ (and $o$ for a thrown linkage) can be chosen such that one of the following holds:
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(A)] $t\ne r$, and $t$ lies in a set $S$ with $d(S)=1$,
\item[(B)] $t=r$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{With fixed joints.} Consider the sets $S$ with $d(S)=1$. By \eqref{eq:sub} and \eqref{eq:one} the union of two of them is again such a set if their intersection is larger than $F$. So two different maximal ones intersect in $F$. No bar joins a moving joint of one to a moving joint of the other, because then their union $S'$ would have $d(S')\le1+1-1$. A moving joint $v$ that is joined to a fixed joint forms such a set $F\cup v$, since $d(F\cup v)=2-j$ with $j\ge1$ bars and $d(F\cup v)\ge1$. Because $d\ge2$ and the moving joints are connected by bars, there is a bar between a moving joint of a maximal set $S_1$ with $d(S_1)=1$ and a joint $r_0\notin S_1$, and $r_0$ lies in no set $S$ with $d(S)=1$. So $d(S)\ge2$ for all $S\ni r_0$, there is no bar from $r_0$ to $F$, and $F\cup r_0$ is stable with $d(F\cup r_0)=2$. Moreover $d(S_1\cup r_0)=3-j\ge2$ with $j\ge1$ bars from $r_0$ to $S_1$, hence $d(S_1\cup r_0)=2$ and $S_1\cup r_0\subset T$.

\emph{Thrown linkages.} The linkage is connected and not rigid. So there are bars from a joint $t_0$ to joints $o$ and $r_0$ that do not lie in a common rigid set. With this choice of $o$ the sets $S$ with $d(S)=1$ are the rigid sets that contain $o$. None of them contains $r_0$, because together with $t_0$ it would be a rigid set that contains both bars. So $F_*\cup r_0$ is stable with $d(F_*\cup r_0)=2$, and $t_0\in T$ since $d(\{o,t_0,r_0\})=2$.

\emph{The bar $tw$.} Let $d\ge3$. Then $T\ne V$. If there are fixed joints, a bar leads from $T\setminus F$ to a joint outside $T$ because the moving joints are connected by bars. In a thrown linkage a bar leads from $T$ to a joint outside $T$. If it starts at $o$, we exchange the names of $o$ and $r_0$. This does not change $T$, the largest set $S\ni o,r_0$ with $2|S|-2-e(S)=2$. So we may assume $t\notin F_*$. If $t$ lies in a set $S$ with $d(S)=1$, put $r=r_0$. This is case (A). Otherwise $F_*\cup t$ is stable with $d(F_*\cup t)=2$. Since $T$ contains $t$ and $d(T)=2$, it lies in $\cl{F_*\cup t}$. This set contains $r_0$, so it lies in $T$, and the two sets are equal. Put $r=t$. This is case (B).
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=.86\textwidth]{choice.pdf}
\caption{Left: the choice of Lemma \ref{lem:choice} for the Petersen graph. The thrown linkage has $d=3$. The heavy joints $o$ and $r$ move uniformly, the joint $v$ is an algebraic function of their positions, and the rod between $r=t$ and $w$ turns freely if the other joints have no masses. This is case (B). Right: a linkage with $d=2$ between two fixed joints, the trees $U$ (orange) and $Z$ (blue) of Lemma \ref{lem:trees}, and an order of the bars as in Lemma \ref{lem:order}.}
\label{fig:choice}
\end{figure}

\paragraph{Rods.} Let $d\ge3$. Put $w_1=w$, $t_1=t$. By Lemma \ref{lem:closure} $T\cup w_1$ is stable with $d(T\cup w_1)=3$. Let $T_1$ be its closure. As long as $T_{j-1}\ne V$, choose a bar from a joint $t_j\in T_{j-1}$ to a joint $w_j\notin T_{j-1}$, and let $T_j=\cl{T_{j-1}\cup w_j}$. Then $d(T_j)=2+j$, so $T_{d-2}=V$. We call the bars $t_jw_j$, $1\le j\le d-2$, the \emph{rods}. Put $p_o^\pm=0$ if the linkage is thrown, and
\begin{equation}\label{eq:coord}
X=p_r^+,\qquad\kappa=p_r^-,\qquad z_j=p_{w_j}^+-p_{t_j}^+\quad(1\le j\le d-2).
\end{equation}

\begin{lemma}\label{lem:coord}
On every component of the configuration space for generic lengths the functions $X,\kappa,z_1,\dots,z_{d-2}$ are algebraically independent. The coordinates of the joints of $T$ are algebraic functions of $X,\kappa$, and those of the joints of $T_j$ are algebraic functions of $X,\kappa,z_1,\dots,z_j$.
\end{lemma}
\begin{proof}
A tangent vector on which $\dd X$ and $\dd\kappa$ vanish is zero on $F_*\cup r$, so it is zero on $T$ by Lemma \ref{lem:closure}(b). If also $\dd z_1$ vanishes on it, it is zero at $w_1$, because the product of the two coordinates of the rod is constant, and hence it is zero on $T_1$. Continuing in this way one sees that the $d$ differentials are linearly independent, and that the differentials of the coordinates of joints of $T_j$ depend on $\dd X,\dd\kappa,\dd z_1,\dots,\dd z_j$.
\end{proof}

\begin{lemma}\label{lem:move}
Let $v\in T\setminus F_*$. As functions of $X,\kappa$ the coordinates of $v$ do not satisfy $\partial p_v^+/\partial\kappa=\partial p_v^-/\partial\kappa=0$ or $\partial p_v^+/\partial X=\partial p_v^+/\partial\kappa=0$, and the same holds after the exchange of $p_v^+,X$ with $p_v^-,\kappa$.
\end{lemma}
\begin{proof}
By Lemma \ref{lem:real} such a relation would hold at real positions. There a velocity $\delta\in\C$ of $r$ in the real plane gives $\dot X=\delta$, $\dot\kappa=\bar\delta$, and $v$ has the velocity $\dot p_v^+=b\,\delta+c\,\bar\delta$, $\dot p_v^-=\bar b\,\bar\delta+\bar c\,\delta$ with $b=\partial p_v^+/\partial X$ and $c=\partial p_v^+/\partial\kappa$. The first relation means $c=\bar b=0$, the second $b=c=0$. So $v$ would not move, but joints that cannot move belong to $F_*$.
\end{proof}

\section{A place at infinity}\label{sec:infinity}

Let $d\ge3$, let the lengths be generic, and let $Q$ be a component of the configuration space. We study the part of $Q$ where $X$ and $\kappa$ are large and the rods are finite.

\paragraph{Sizes.} Let $L=\C(Q)$ be the field of rational functions on $Q$. By Lemma \ref{lem:coord} it is a finite extension of $\C(X,\kappa,z_1,\dots,z_{d-2})$. Fix an irrational $\varrho>0$. For a polynomial in $X,\kappa$ whose coefficients are polynomials in the $z_j$, let its \emph{size} be the largest value $i+j\varrho$ among the monomials $X^i\kappa^j$ that occur. This defines a function $\size:L\setminus0\to\R$ with
\[
\size(fh)=\size(f)+\size(h),\qquad\size(f+h)\le\max(\size(f),\size(h)),\qquad\size=0\ \text{on }\C\setminus0,
\]
first on $\C(X,\kappa,z)$ and then, by the extension theorem for valuations, on $L$. Here $-\size$ is a valuation. Its residue field $k$ consists of the functions of size $\le0$ modulo those of size $<0$. The classes of $z_1,\dots,z_{d-2}$ in $k$ are algebraically independent over $\C$. The bar equations give $\size(x_e)+\size(y_e)=0$.

\begin{lemma}\label{lem:sizes}
For any two different joints $u,v$
\[
\size(p_u^+-p_v^+)\in\{1,0,-\varrho\},\qquad\size(p_u^--p_v^-)\in\{\varrho,0,-1\}.
\]
\end{lemma}
\begin{proof}
The differences are not zero in $L$, by Lemma \ref{lem:real}. For a real number $c$ the relation $\size(p_u^+-p_v^+)\le c$ is an equivalence relation on $V$, and so is the relation with $<c$. Let $r_c^+$ be the number of classes of the second relation minus the number of classes of the first. Two fixed joints have a difference of size $0$. For $c=0$ we subtract $|F_*|-1$, because the positions of the fixed joints are given. Let $r_c^-$ be defined in the same way for $p^-$ and $-c$, and let $E_c$ be the set of bars with $\size(x_e)=c$, so $\size(y_e)=-c$. When $c$ runs from $-\infty$ to $\infty$, the classes for $p^+$ change from single joints to the whole set $V$, and the same holds for $p^-$. Therefore
\begin{equation}\label{eq:sum}
\sum_c(r_c^++r_c^--|E_c|)=2\bigl(|V|-1-(|F_*|-1)\bigr)-|E|=d .
\end{equation}

Fix $c$ and an element of size $c$. After division by it the differences $p_u^+-p_v^+$ of size $\le c$ have classes in $k$, and so have the differences $p_u^--p_v^-$ of size $\le-c$ after multiplication by it. These classes are the differences of numbers $\alpha_v$ and of numbers $\zeta_v$, where $\alpha$ is constant on the classes of $<c$ and $\zeta$ on the classes of $<-c$. In each class of $\le c$ and of $\le-c$ one number may be chosen, and it is taken to be zero at a fixed joint if there is one. If $c=0$, $\alpha$ and $\zeta$ are the given coordinates at the fixed joints. So $(\alpha,\zeta)$ is a point of an affine space of dimension $r_c^++r_c^-$ with
\begin{equation}\label{eq:phi}
\alpha_e\,\zeta_e=a_e\qquad(e\in E_c),
\end{equation}
where $\alpha_e,\zeta_e$ are the differences along $e$. The lengths and the positions of the fixed joints are generic. So the map $\Phi_c:(\alpha,\zeta)\mapsto(\alpha_e\zeta_e)_{e\in E_c}$, together with the positions of the fixed joints for $c=0$, is dominant, and its fibre \eqref{eq:phi} is smooth of dimension
\[
f_c=r_c^++r_c^--|E_c|\ge0 .
\]
If $c\ne0$ and $r_c^++r_c^->0$, then $(\alpha,\zeta)\ne0$, and the fibre contains the curve $(\lambda\alpha,\lambda^{-1}\zeta)$. So $f_c\ge1$. This applies to $c=1$, since $\size(p_r^+-p_v^+)=1$ for $v\in F_*$, and to $c=-\varrho$, since $\size(p_r^--p_v^-)=\varrho$. For $c=0$ the classes of $z_1,\dots,z_{d-2}$ are functions of $\alpha$, so $f_0\ge d-2$. By \eqref{eq:sum} these are equalities, and there is no other $c$ with $r_c^++r_c^->0$.
\end{proof}

\begin{lemma}\label{lem:series}
There are constants $\alpha_v,\beta_v$, a point $z^0\in\C^{d-2}$ and functions $\xi_v,\eta_v$ that are holomorphic for small $1/X,1/\kappa,z-z^0$, such that the points
\begin{equation}\label{eq:series}
p_v^+=\alpha_vX+\xi_v(1/X,1/\kappa,z),\qquad p_v^-=\beta_v\kappa+\eta_v(1/X,1/\kappa,z)
\end{equation}
lie on $Q$. Here $\alpha_r=\beta_r=1$, $\xi_r=\eta_r=0$, and $\alpha=\beta=0$ on $F_*$. For $v\in T$ the functions $\xi_v,\eta_v$ do not depend on $z$.
\end{lemma}
\begin{proof}
Choose nested representatives, one joint in every class of $\size(p_u^+-p_v^+)\le0$ and of $\size(p_u^+-p_v^+)\le-\varrho$, and the same for $p^-$ with $\le0$ and $\le-1$. Let it be a fixed joint or $r$ if the class contains one; no class contains both. Write
\[
p^+=X\tilde\alpha+\tilde\xi+\kappa^{-1}\tilde\gamma,\qquad p^-=\kappa\tilde\beta+\tilde\eta+X^{-1}\tilde\zeta ,
\]
where $\tilde\alpha$ is constant on the classes of $\le0$, $\tilde\xi$ is constant on the classes of $\le-\varrho$ and zero on the chosen joints of the classes of $\le0$, and $\tilde\gamma$ is zero on the chosen joints of the classes of $\le-\varrho$. At the fixed joints $\tilde\alpha=\tilde\gamma=0$, and $\tilde\xi$ has the given values. For $p^-$ the conditions are analogous. In particular $\tilde\alpha_r=\tilde\beta_r=1$, and the other terms vanish at $r$. The bars of $E_1$ have $\tilde\beta_e=\tilde\eta_e=0$, the bars of $E_0$ have $\tilde\alpha_e=\tilde\beta_e=0$, and the bars of $E_{-\varrho}$ have $\tilde\alpha_e=\tilde\xi_e=0$. So the bar equations are
\[
\begin{gathered}
\bigl(\tilde\alpha_e+X^{-1}\tilde\xi_e+X^{-1}\kappa^{-1}\tilde\gamma_e\bigr)\tilde\zeta_e=a_e,\qquad
(\tilde\xi_e+\kappa^{-1}\tilde\gamma_e)(\tilde\eta_e+X^{-1}\tilde\zeta_e)=a_e,\\
\tilde\gamma_e\bigl(\tilde\beta_e+\kappa^{-1}\tilde\eta_e+X^{-1}\kappa^{-1}\tilde\zeta_e\bigr)=a_e .
\end{gathered}
\]
At $1/X=1/\kappa=0$ they are the equations \eqref{eq:phi} for $c=1,0,-\varrho$, and the elements of $L$ give a solution of them in $k$. The solution sets are smooth, of dimension $1,d-2,1$, and the normalization at $r$ makes the first and the last zero-dimensional. The classes of the $z_j$ are algebraically independent functions on the component of the second that contains the solution, so $z=(z_1,\dots,z_{d-2})$ are local coordinates on it near a generic point. By the implicit function theorem the solutions near this point are holomorphic functions of $1/X,1/\kappa,z$. To justify the component assertion, take the completion for $-\size$. The nested choices put all displayed unknowns in the valuation ring. The residue solution is algebraic separable over $\C(z)$, and a primitive element lifts uniquely with its prescribed residue by Hensel's lemma. Thus the formal implicit solution has coefficients in this lifted field. Its series converges in the valuation since $1/X,1/\kappa$ have strictly positive values. Uniqueness at a simple root identifies it with the original unknowns in the completion. The evaluation of these series is injective by irrationality of $\varrho$ and the nonzero residues of nonzero lifted coefficients. Thus all the equations of $Q$ hold as series, and on the complex analytic branch after taking a regular value of $z$. For $1/X=0$ the equations for $(\tilde\alpha,\tilde\zeta)$ do not contain $\kappa$ and $z$. Hence $\tilde\alpha=\alpha+O(1/X)$ with a constant $\alpha$, and $X\tilde\alpha-X\alpha$ is holomorphic. The same holds for $\tilde\beta$. The last statement follows from Lemma \ref{lem:coord}.
\end{proof}

By \eqref{eq:series} the elements of $L$ are quotients of convergent power series in $1/X,1/\kappa,z-z^0$. For every irrational $\varrho'>0$ the largest value $i+j\varrho'$ among the monomials $X^i\kappa^j$ of a series defines a size on $L$, and Lemma \ref{lem:sizes} applies to it. So the differences \eqref{eq:series} have sizes as in the lemma for every irrational $\varrho>0$.

\paragraph{The kinetic energy.} The time is denoted by $s$, and derivatives with respect to $s$ also by a prime. Let $g$ be the bilinear form of \eqref{eq:g}. If $D=g(\alpha,\beta)\ne0$, put
\[
\tX=X+\frac{g(\xi,\beta)}D,\qquad\tk=\kappa+\frac{g(\alpha,\eta)}D .
\]
Then \eqref{eq:series} gives
\begin{equation}\label{eq:square}
2K=D\,\dot{\tX}\dot{\tk}+g(\dot\xi,\dot\eta)-\frac1Dg(\dot\xi,\beta)\,g(\alpha,\dot\eta).
\end{equation}
For small $\sigma$ let $\tX=\hX/\sigma$ and $\tk=\hk/\sigma$. Where $\hX,\hk\ne0$, the numbers $1/X$ and $1/\kappa$ are holomorphic functions of $\hX,\hk,z,\sigma$ and vanish for $\sigma=0$. Hence
\begin{equation}\label{eq:scaled}
2\sigma^2K=D\,\hX'\hk'+\sigma^2\cG
\end{equation}
with a function $\cG$ of the coordinates, their velocities and $\sigma$ that is holomorphic at $\sigma=0$. For $\sigma=0$ it is a quadratic form $\cG_0$ in $z'$ with coefficients that depend on $z$. If $D\ne0$ and $\cG_0$ is non-degenerate at $z^0$, the equations of motion are holomorphic in $\sigma$ near $\sigma=0$. For $\sigma=0$
\begin{equation}\label{eq:uniform}
\hX=P(s-s_X),\qquad\hk=R(s-s_\kappa),
\end{equation}
and $z$ moves on a geodesic of $\cG_0$.

\section{Return maps}\label{sec:maps}

Let $c$ be a closed curve in the plane of complex time, and continue the motion with the initial state $x\in\M$ along $c$. The state at the end is a holomorphic function of $x$, the \emph{return map} of $c$. It is symplectic, and it preserves every meromorphic first integral, because a first integral is constant along the continued motion. For two maps put $[A,B]=ABA^{-1}B^{-1}$ and $C_{j+1}=[C_j,C_{j-1}]$ for $j\ge1$.

\begin{proposition}\label{prop:maps}
Let $\Delta$ be a polydisc in local coordinates of $\M$ and $\Delta'$ the polydisc with the same centre and half the radii. There is a number $\delta>0$ that depends only on $\Delta$ such that the following holds for all holomorphic maps $C_0,C_1$ on $\Delta$ with $|C_i(x)-x|<\delta$.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item[(a)] All $C_j$ are defined and holomorphic on $\Delta'$, and $C_j\to1$ uniformly on $\Delta'$. If $C_0,C_1$ depend holomorphically on parameters, so do all $C_j$.
\item[(b)] If $C_0,C_1$ are return maps and there is a complete set of meromorphic first integrals, then $C_j=1$ for all large $j$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $\|\cdot\|_\varrho$ be the supremum on the polydisc of radius $\varrho$. Cauchy's estimates give
\[
\|[A,B]-1\|_{\varrho-\vt}\le\frac{\mathrm{const}}\vt\,\|A-1\|_\varrho\,\|B-1\|_\varrho
\]
if $\|A-1\|_\varrho$ and $\|B-1\|_\varrho$ are small compared with $\vt$. Take $\vt$ proportional to $2^{-j}$ in the step from $C_j$ to $C_{j+1}$. The norms $e_j$ of $C_j-1$ satisfy $e_{j+1}\le\mathrm{const}\cdot2^je_je_{j-1}$, so they tend to $0$ if $e_0,e_1$ are small.

(b) Let $\mathcal P$ be the set of all first integrals that arise from the given ones by sums, products and Poisson brackets. Near a generic point of $\Delta'$ choose $g_1,\dots,g_N\in\mathcal P$ with independent differentials, such that all elements of $\mathcal P$ are functions of them. Let $\M$ have the dimension $2n$, and let $e=2n-N$ be the dimension of the common level sets. They are isotropic, so their tangent spaces are contained in their orthogonal complements, which are spanned by the $N$ Hamiltonian vector fields of the $g_i$. Therefore the matrix of the brackets $\br{g_i}{g_j}$ has the rank $N-e$. These brackets are functions of $g_1,\dots,g_N$. By Darboux's theorem we may assume that
\[
(g_1,\dots,g_N)=(I_1,\dots,I_e,\,p_1,\dots,p_l,\,q_1,\dots,q_l),\qquad\br{p_i}{q_j}=\delta_{ij},
\]
and all other brackets are zero. Functions $\varphi_1,\dots,\varphi_e$ complete them to canonical coordinates of $\M$. A return map $C$ close to the identity preserves $I,p,q$. It is symplectic, so $\varphi_i\circ C-\varphi_i$ commutes with $I,p,q$ and is a function of $I$. Hence
\[
C:(I,\varphi,p,q)\mapsto(I,\varphi+a(I),p,q),
\]
and two such maps commute. For large $j$ both $C_j$ and $C_{j+1}$ have this form near the chosen point. So $C_{j+2}=1$ there, and hence on $\Delta'$.
\end{proof}

\paragraph{First terms.} If $A=1+\sigma^aU+O(\sigma^{a+1})$ and $B=1+\sigma^bW+O(\sigma^{b+1})$ with vector fields $U,W$, then $[A,B]=1\pm\sigma^{a+b}[U,W]+O(\sigma^{a+b+1})$ with the bracket of vector fields. For Hamiltonian vector fields this is the Poisson bracket of the Hamiltonians, up to the sign. Let $\Lambda_0+\sigma^a\Lambda_1+O(\sigma^{a+1})$ be a Lagrangian, and let the motions of $\Lambda_0$ be single-valued near the closed curve $c$. The return map of $c$ is then $1+\sigma^a\br\cdot h+O(\sigma^{a+1})$ with
\begin{equation}\label{eq:h}
h=-\oint_c\Lambda_1\,\dd s ,
\end{equation}
where the integral is taken along the motion of $\Lambda_0$. A term of lower order that is holomorphic inside $c$ along these motions does not contribute, because the return map of a system that is holomorphic inside $c$ is the identity.

The first lemma belongs to a rod that turns freely with the angle $\theta$ and the angular velocity $\omega$.

\begin{lemma}\label{lem:rod}
Let $\br\theta\omega$ be a non-zero constant, let $s_0\ne s_1$, and for $i=0,1$ let
\[
c_i=\rho_i^+(\omega)\,e^{i(\theta+\omega s_i)}+\rho_i^-(\omega)\,e^{-i(\theta+\omega s_i)}
\]
with polynomials $\rho_i^\pm$ that are not both zero. Put $c_{j+1}=\br{c_j}{c_{j-1}}$ for $j\ge1$. Then no $c_j$ is constant.
\end{lemma}
\begin{proof}
Let $\Theta=\theta+\omega s_0$ and $T=s_1-s_0$. All $c_j$ are sums of terms $\rho\,\mathsf e$ with $\mathsf e=e^{i(\mu\Theta+\nu\omega T)}$, $(\mu,\nu)\in\Z^2$, and polynomials $\rho$ in $\omega$. For $\br\theta\omega=1$
\[
\br{\rho\,\mathsf e}{\rho_*\mathsf e_*}=\bigl(T(\nu\mu_*-\mu\nu_*)\,\rho\rho_*+i\mu\,\rho\rho_*'-i\mu_*\rho_*\rho'\bigr)\,\mathsf e\,\mathsf e_* .
\]
The pairs $(\mu,\nu)$ are $\pm(1,0)$ for $c_0$ and $\pm(1,1)$ for $c_1$, and they add in every bracket. Order $\Z^2$ by a linear function that is injective on $\Z^2$, and call the term with the largest pair the top term. If the bracket of the top terms of $c_j$ and $c_{j-1}$ is not zero, it is the top term of $c_{j+1}$. The determinant of the pairs of the top terms of $c_0,c_1$ is $\pm1$. It only changes its sign from step to step, so it is $\pm1$ for all consecutive top terms. Hence the first summand above has a larger degree in $\omega$ than the other two, and the bracket of the top terms is not zero. The pairs of the top terms are not $(0,0)$, because their determinants are not zero. So no $c_j$ is constant.
\end{proof}

In the second lemma nothing turns freely.

\begin{lemma}\label{lem:fib}
Let $q,w,y$ be algebraically independent functions with $\br qw=0$, $\br qy=-\nu q$, $\br wy=\nu w$ for a constant $\nu\ne0$, and
\[
c_0=\lambda_0\,q^2w^2\,y^{-3},\qquad c_1=\lambda_1\,q^2w^2\,(y+aw-bq)^{-3}
\]
with constants $\lambda_0,\lambda_1,a\ne0$ and $b$. Put $c_{j+1}=\br{c_j}{c_{j-1}}$ for $j\ge1$. Then no $c_j$ is constant.
\end{lemma}
\begin{proof}
Expand at a generic point of $\{y=0\}$. If $\Gamma,\Gamma_*$ are functions of $q,w$, then
\[
\br{\Gamma y^{-\rho}}{\Gamma_*y^{-\rho_*}}=\bigl(\rho\,\Gamma\br{\Gamma_*}y-\rho_*\Gamma_*\br\Gamma y\bigr)y^{-\rho-\rho_*-1}.
\]
The product $qw$ commutes with $y$. For $w\to\infty$ and constant $qw$ let $\Gamma=\gamma\,w^n(1+O(w^{-2}))$ with $\gamma$ depending on $qw$ only, and similarly $\Gamma_*$. Then the coefficient above is
\[
\nu(\rho n_*-\rho_*n)\,\gamma\gamma_*w^{n+n_*}(1+O(w^{-2})) .
\]
Here $c_0$ has $(\rho_0,n_0)=(3,0)$. On $\{y=0\}$ the function $c_1$ is $\lambda_1q^2w^2(aw-bq)^{-3}$, so $(\rho_1,n_1)=(0,-3)$. Hence $c_j=\gamma_jw^{n_j}(1+O(w^{-2}))\,y^{-\rho_j}+O(y^{-\rho_j+1})$ with
\[
\rho_{j+1}=\rho_j+\rho_{j-1}+1,\qquad n_{j+1}=n_j+n_{j-1},
\]
and up to the factor $\nu$ the step to $\gamma_{j+1}$ multiplies $\gamma_j\gamma_{j-1}$ by $-N_j$ with $N_j=\rho_{j-1}n_j-\rho_jn_{j-1}$. Let $F_0,F_1,F_2,\dots=0,1,1,\dots$ be the Fibonacci numbers. Then $n_j=-3F_j$. The numbers $\rho_j+1$ satisfy the recursion of the $n_j$, so $(\rho_{j-1}+1)n_j-(\rho_j+1)n_{j-1}$ changes only its sign from step to step. Its value for $j=1$ is $-12$. Since $n_j-n_{j-1}=n_{j-2}$, this gives $N_1=-9$ and
\[
N_j=-3\bigl((-1)^{j-1}4-F_{j-2}\bigr)\qquad(j\ge2).
\]
It is never zero, because $4$ is not a Fibonacci number. For $j\ne1$ the function $c_j$ has a pole along $\{y=0\}$, and $c_1$ is not constant.
\end{proof}

\section{Three or more degrees of freedom}\label{sec:three}

Let $d\ge3$, let the lengths be generic and $Q$ a component of the configuration space. We use the joints and rods of Section \ref{sec:choice} and the functions \eqref{eq:series}. The first step is to find special masses for which no $C_j$ becomes trivial.

\paragraph{Special masses.} In case (B) of Lemma \ref{lem:choice} there is a bar $h$ between a joint $f\in F_*$ and a joint $v\in T\setminus(F_*\cup r)$. To see this let $S=T\setminus(F_*\cup r)$. From $d(T)=2$ it follows that $e(T)=2|S|$, and no bar joins $r$ to $F_*$. Let $C$ be a connected component of the graph with the joints $S$ and the bars between them. Since $F_*\cup r$ is stable, $d(F_*\cup r\cup C)\ge2$, so at most $2|C|$ bars of $T$ have an end in $C$, hence $2|C|$ for every component. At most $2(|C|+1)-3$ bars lie in $C\cup r$, so a bar leads from $C$ to $F_*$.

Let the masses be
\begin{equation}\label{eq:special}
m_r=1,\qquad m_o=1\ \text{(thrown)},\qquad m_v=\ve\ \text{(case (B))},\qquad m_{w_j}=\mu\nu^{j-1}\quad(1\le j\le d-2),
\end{equation}
and let all other masses be zero.

\begin{lemma}\label{lem:regular}
For generic $z^0$ and small $\ve,\mu,\nu$ with $\mu\nu\ne0$ one has $D\ne0$, and $\cG_0$ is non-degenerate at $z^0$. The equations of motion that belong to \eqref{eq:scaled} have holomorphic extensions to $\mu=0$ and to $\nu=0$. For $\mu=0$ the joints of $T$ move as if the other joints did not exist. For $\mu=\nu=0$ also the rod $t\,w$ moves as if the joints outside $T\cup w$ did not exist.
\end{lemma}
\begin{proof}
For $\ve=\mu=0$ one has $D=1$, or $D=\frac12$ if the linkage is thrown. By Lemma \ref{lem:coord} $z_j$ occurs only in the positions of joints outside $T_{j-1}$, where $T_0=T$. Of these joints only $w_j,w_{j+1},\dots$ have masses, and these masses contain the factor $\mu\nu^{j-1}$. So the derivatives of $K$ with respect to $z_j$ and $z_j'$ contain the factor $\mu\nu^{j-1}$, and the equation of motion for $z_j$ can be divided by it. At $1/X=1/\kappa=0$
\[
\cG_0=\mu\sum_j\nu^{j-1}\,\xi_{w_j}'\,\eta_{w_j}'+O(\mu^2),\qquad \xi_{w_j}=\xi_{t_j}+z_j,\qquad\eta_{w_j}=\eta_{t_j}+\frac{a_j}{z_j},
\]
where $a_j$ is the squared length of the rod $t_jw_j$ and $\xi_{t_j},\eta_{t_j}$ depend on $z_1,\dots,z_{j-1}$ only. After the division the coefficients of the accelerations $z_i''$ in the $j$-th equation form a matrix that for $\mu=\nu=0$ is triangular with the diagonal entries $-a_j/z_j^2$. So it is invertible for small $\mu,\nu$.
\end{proof}

Fix initial values, and let $s_X=\tau$, $s_\kappa=-\tau$ in \eqref{eq:uniform} with a small $\tau>0$, such that the motion $z(s)$ for $\sigma=0$ is holomorphic for $|s|\le2\tau$. Let $C_0$ be the return map of the curve that leads from $s=0$ on a straight line to the neighbourhood of $s_\kappa$, once round $s_\kappa$ on a small circle, and back. Let $C_1$ be the return map of the corresponding curve for $s_X$. By \eqref{eq:scaled} and Lemma \ref{lem:regular} they are holomorphic functions of the state in a fixed polydisc, of $\sigma$ near $0$ and of the masses. For $\sigma=0$ they are the identity.

\paragraph{The rod.} Let $\mu=\nu=0$. Then $C_0,C_1$ act on the states of $T\cup w$. Let $P^+(s),P^-(s)$ be the coordinates of $t$ in the plane, and let $x=\sqrt a\,e^{i\theta}$, $y=\sqrt a\,e^{-i\theta}$ be the differences $p_w^\pm-p_t^\pm$, where $a$ is the squared length of the rod. Up to the factor $m_w$ and a function of $s$ the Lagrangian of the rod is
\begin{equation}\label{eq:rod}
\tfrac12a\,\theta'^2+\tfrac12\bigl(P^+{}'y'+P^-{}'x'\bigr).
\end{equation}
The joint $r$ moves uniformly up to small terms. We consider the two cases.

\begin{proposition}\label{prop:A}
Consider case (A) of Lemma \ref{lem:choice} and let $\mu=\nu=0$. For every $j$ there are arbitrarily small $\sigma\ne0$ with $C_j\ne1$.
\end{proposition}
\begin{proof}
Now $T$ has masses only at $r$ and, if it is thrown, at $o$. So $\tX=X$ and $\tk=\kappa$ are linear functions of $s$, and $C_0,C_1$ do not change them. Relative to a uniformly moving frame $P^+=\alpha_tX+\xi_t$ and $P^-=\beta_t\kappa+\eta_t$, where $\xi_t,\eta_t$ are power series in $1/X=\sigma/\hX$ and $1/\kappa=\sigma/\hk$.

\emph{Both series contain what is needed.} We claim that a monomial with a factor $1/\kappa$ occurs in $\xi_t$ or in $\eta_t$, and that a monomial with a factor $1/X$ occurs in $\xi_t$ or in $\eta_t$. Suppose that $1/\kappa$ does not occur. Then $\partial p_t^+/\partial\kappa=0$ and $\partial p_t^-/\partial\kappa=\beta_t$. Since $t$ lies in a set $S$ with $d(S)=1$, the differentials of $p_t^+$ and $p_t^-$ are linearly dependent. So $\beta_t\,\partial p_t^+/\partial X=0$. Both possibilities contradict Lemma \ref{lem:move}. The other statement follows in the same way.

\emph{First terms.} Let $n$ be the smallest degree of the monomials $X^{-i}\kappa^{-j}$ with $j\ge1$ in $\xi_t,\eta_t$, and let $\xi^{(n)},\eta^{(n)}$ be the sums of all monomials of degree $n$, with $\hX,\hk$ in place of $X,\kappa$. In \eqref{eq:rod} the terms of lower order than $\sigma^n$ are holomorphic inside the loop round $s_\kappa$. By \eqref{eq:h} $C_0$ has on functions of $\theta$ and $\omega=\theta'$ the first term $\sigma^n\br\cdot{c_0}$ with
\[
c_0=-\frac12\oint\bigl(\xi^{(n)}{}'y'+\eta^{(n)}{}'x'\bigr)\dd s=\frac12\oint\bigl(\xi^{(n)}y''+\eta^{(n)}x''\bigr)\dd s=-\frac{\omega^2}2\oint\bigl(\xi^{(n)}y+\eta^{(n)}x\bigr)\dd s ,
\]
where $x,y$ are taken for the uniform rotation $\theta(s)=\theta+\omega s$. For a monomial with $j\ge1$
\[
\oint\hX^{-i}\hk^{-j}\,y\,\dd s=\frac{2\pi i}{(j-1)!\,R^j}\,\bigl(\hX^{-i}y\bigr)^{(j-1)}(s_\kappa),
\]
and this is $e^{-i(\theta+\omega s_\kappa)}$ times a polynomial in $\omega$ of degree $j-1$. The monomials in $\xi^{(n)}$ have different $j$, so the sum is not zero if $\xi^{(n)}$ contains a monomial with $j\ge1$. The same holds for $\eta^{(n)}$ with $e^{i(\theta+\omega s_\kappa)}$. So $c_0$ has the form required in Lemma \ref{lem:rod} with $s_0=s_\kappa$. In the same way $C_1$ has a first term $\sigma^{n'}\br\cdot{c_1}$ with $c_1$ as in the lemma and $s_1=s_X$. Hence the first term of every $C_j$ on functions of $\theta,\omega$ is a power of $\sigma$ times $\pm\br\cdot{c_j}$, and by the lemma it is not zero.
\end{proof}

\begin{proposition}\label{prop:B}
Consider case (B) of Lemma \ref{lem:choice} and let $\mu=\nu=0$. For every $j$ there are arbitrarily small $\sigma,\ve\ne0$ with $C_j\ne1$.
\end{proposition}
\begin{proof}
\emph{The force on $r$.} Now $t=r$. Let $h$ be the bar between $f\in F_*$ and $v$, let $a_h$ be its squared length, and
\[
x_h=p_v^+-p_f^+=\sqrt{a_h}\,e^{i\varphi},\qquad y_h=p_v^--p_f^-=\sqrt{a_h}\,e^{-i\varphi}.
\]
By Lemma \ref{lem:coord} $\varphi$ is a function of $X,\kappa$. For $\ve=0$ the joints $r$ and $f$ move uniformly. The term $\frac\ve2(p_f^++x_h)'(p_f^-+y_h)'$ of the Lagrangian gives, in the first order in $\ve$, the accelerations
\begin{equation}\label{eq:force}
P^+{}''=-\ve\Bigl(x_h''\frac{\partial y_h}{\partial\kappa}+y_h''\frac{\partial x_h}{\partial\kappa}\Bigr)=-2\ve a_h\,\varphi''\,\frac{\partial\varphi}{\partial\kappa},\qquad
P^-{}''=-2\ve a_h\,\varphi''\,\frac{\partial\varphi}{\partial X}
\end{equation}
of $r$, where $\varphi''$ is the second derivative of $\varphi(X(s),\kappa(s))$ for linear functions $X(s),\kappa(s)$.

\emph{Its singularities.} By Lemma \ref{lem:sizes} the difference $p_v^+-p_f^+$ has one of the sizes $1,0,-\varrho$, for every irrational $\varrho>0$. In the third case $\varrho$ may be chosen arbitrarily large, so every monomial of the difference contains $1/\kappa$. Hence in all cases
\[
i\varphi=\vt_1\log X-\vt_2\log\kappa+\psi(1/X,1/\kappa),\qquad(\vt_1,\vt_2)\in\{(1,0),(0,0),(0,1)\},
\]
with a power series $\psi$. Therefore $\partial\varphi/\partial\kappa$ is a power series in $1/X,1/\kappa$ in which every monomial contains $1/\kappa$, and in $\partial\varphi/\partial X$ every monomial contains $1/X$. The function $\varphi''$ is a quadratic form in $X',\kappa'$ whose coefficients are power series in $1/X,1/\kappa$ with monomials of degree at least $2$. By Lemma \ref{lem:move} neither derivative of $\varphi$ vanishes identically. Also $\varphi''$ does not, because otherwise $i\varphi=b_1X+b_2\kappa+b_3$ with constants $b_i$, while $e^{i\varphi}$ is an algebraic function of $X,\kappa$ and not constant. So $\varphi''\,\partial\varphi/\partial\kappa\ne0$, every monomial in it contains $1/\kappa$ and has degree at least $3$, and the same holds for $\varphi''\,\partial\varphi/\partial X$ with $1/X$.

\emph{First terms.} Put $X=\hX/\sigma$, $\kappa=\hk/\sigma$ in \eqref{eq:force}. Let $\sigma^n$ be the lowest power of $\sigma$ with which a monomial that contains $1/\kappa$ occurs in one of the two functions \eqref{eq:force}. Then $n\ge1$. By \eqref{eq:rod} the rod feels only the acceleration of $r$, since $a\,\theta''=\frac i2(P^+{}''y-P^-{}''x)$. Hence $C_0$ acts on functions of $\theta,\omega$ in the first order in $\ve$ by $\ve\sigma^n\br\cdot{c_0}+O(\ve\sigma^{n+1})$ with
\[
c_0=\frac12\oint\bigl(P^+{}''y+P^-{}''x\bigr)\dd s ,
\]
taken with the terms of order $\sigma^n$ of \eqref{eq:force} divided by $\ve\sigma^n$. The monomials of this order that contain $1/\kappa$ have the form $\hX^{-i}\hk^{-j}$ with $i+j=n+2$ and coefficients that depend on $P,R$, and different $j$ give different degrees in $\omega$. So $c_0$ has the form required in Lemma \ref{lem:rod} with $s_0=s_\kappa$. Likewise $C_1$ gives $\ve\sigma^{n'}\br\cdot{c_1}$ with $s_1=s_X$.

\emph{The motion of $T$.} Here $C_0$ and $C_1$ also change $\hX,\hk$ and their velocities. In the first order in $\ve$ we have $X''=P^+{}''$ if there are fixed joints. If the linkage is thrown, the centre of mass of $o,r,v$ moves uniformly, so $X''=2P^+{}''+\ve x_h''$. The term $x_h''$ is the second derivative of a single-valued function and contributes nothing after a closed loop. The other terms change $\hX,\hk,\hX',\hk'$ by $O(\ve\sigma^{n+1})$ for $C_0$ and $O(\ve\sigma^{n'+1})$ for $C_1$, because $\hX=\sigma X$. This is smaller by the factor $\sigma$ than the change of the rod.

\emph{Commutators.} Write $C_i=1+\ve U_i+O(\ve^2)$. Then $C_j=1+\ve^{F_{j+1}}U_j+O(\ve^{F_{j+1}+1})$ with the Fibonacci numbers $F_1=F_2=1$, and $U_{j+1}=\pm[U_j,U_{j-1}]$. By induction $U_j$ acts on functions of $\theta,\omega$ by $\pm\sigma^{n_j}\br\cdot{c_j}+O(\sigma^{n_j+1})$ and on $\hX,\hk,\hX',\hk'$ by $O(\sigma^{n_j+1})$, where $n_{j+1}=n_j+n_{j-1}$ and $c_{j+1}=\br{c_j}{c_{j-1}}$. By Lemma \ref{lem:rod} no $c_j$ is constant. So for given $j$ one has $U_j\ne0$ if $\sigma\ne0$ is small, and then $C_j\ne1$ if $\ve\ne0$ is small.
\end{proof}

\section{A finite test for meromorphic integrability}\label{sec:jets}

There is a difficulty in varying the masses. Return maps involve periods. A holomorphic nonvanishing test for each commutator would leave countably many analytic exceptional sets. We give a finite algebraic test that avoids evaluating these periods.

\begin{theorem}\label{thm:jet}
Suppose return maps on a phase chart are holomorphic in state and auxiliary parameters, preserve the parameters, and are the identity at zero parameters. At nonzero parameters in an open set accumulating at zero suppose the system has complete meromorphic families, which may vary arbitrarily with the parameters. Let $D_*$ be the dimension of the chart including parameters. Then the group of return germs at zero parameters has derived length at most $2D_*-1$.
\end{theorem}
\begin{proof}
Use a finite symmetric set $S(0)$ of generators. Given $p\ge1$, take for $S(j+1)$ the commutators of elements of $S(j)$ with those of $S(l)$, $\max(0,j-p)\le l\le j$, and their inverses. All these words converge uniformly to the identity on a common smaller polydisc as $j\to\infty$. Indeed with radius losses proportional to $2^{-j}$ the bound of Proposition~\ref{prop:maps} gives
\[
 e_{j+1}\le C2^je_j\max_{\max(0,j-p)\le l\le j}e_l
\]
for the largest displacement in each set. Induction gives $e_j\le a4^{-j}$ on choosing $a$ sufficiently small depending on $p$, then shrinking the parameters. For a fixed integrable parameter all sufficiently late maps commute near a regular point by the same proposition. Thus some $S(j)$ is trivial. The set on which this happens for a given $j$ is closed. Baire's theorem and the identity principle make one $S(j)$ trivial as germs in all variables. An open subset of a real coordinate slice of maximal totally real dimension also suffices, by uniqueness on such a slice.

Each germ has unipotent linear part, a shear from parameter to state. For $p$ large in terms of $D_*$, Rib\'on's theorem on $p$-pseudo-solvable groups \cite[Theorem 4.1]{Ri} gives solvability. The unipotent bound of Martelo and Rib\'on \cite[Theorem 1.4 in the preprint]{MRi} gives the stated length. For infinitely many generators apply the argument to every finite subset.
\end{proof}

\begin{proposition}\label{prop:jet}
Suppose further that in coordinates constant along the zero-parameter motion the equations have zero constant term in the parameters. Suppose their Taylor coefficients in parameters and state displacements are rational in time with coefficients algebraic in the data. Take a generating system of loops about all finite poles. On every finite jet the derived length of the Zariski closure of the return group is the derived length of an explicitly algebraic nilpotent Lie algebra.
\end{proposition}
\begin{proof}
Include parameters, with zero derivatives, among the variables. On monomials through total degree $N$ differentiation preserves the truncation ideal and increases parameter degree. The resulting linear system is strictly triangular in a suitable order. It computes the substitution on jets since the monomials along a solution satisfy this system. Write its matrix as $M(t)$. With a rational unitriangular gauge reduce it to
\[
 \sum_{i=1}^h A_i/(t-a_i).
\]
Indeed work up the successive superdiagonals. At distance $l$ from the diagonal the gauge $1+U_l$ supported off the identity at that distance subtracts $U_l'$ there without altering lower distances. Partial fractions integrate the polynomial and all higher poles rationally. Everything so far is algebraic, including the constant conjugation at the base point.

Let $\mathfrak h$ be the Lie algebra generated by the $A_i$. Transport lies in $\exp\mathfrak h$, a closed algebraic group because exponential and logarithm are polynomials on these triangular matrices. In the abelianization the logarithms of the monodromies are $2\pi i A_i$ by integration. They generate $\mathfrak h$: replacing generators by lifts modulo the derived algebra changes each bracket of length $l$ by terms of length at least $l+1$, and the lower central series ends. The Zariski closure contains each logarithm's entire one-parameter group by taking integer powers. Thus its Lie algebra is $\mathfrak h$. Exponentiation identifies the derived series of the connected unipotent group with that of its Lie algebra. A derived word identity on the original group holds on its closure by polynomiality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mero}]
Set
\[
 s=\tau t,\qquad \hX=\tau U,\quad \hk=\tau W,\qquad
 \sigma=\tau^4 b .
\]
Use $P=\hX'$, $R=\hk'$ and $z,z'$ as the remaining state variables, primes denoting $s$ derivatives. At $\tau=0$ the variables $U-Pt,W-Rt,P,R,z,z'$ are constant. To verify regularity, each reciprocal in \eqref{eq:series} starts in order $\tau^3$ and each differentiation in $\hX,\hk$ costs at most one power of $\tau$. The equations from \eqref{eq:scaled} require at most two such derivatives of the position functions. Divide the $z$ rows by $\sigma^2$ before inversion. At zero the acceleration matrix is block diagonal with nonsingular flat block and the metric of $\cG_0$, and the $t$ derivatives of velocities acquire the factor $\tau$. Taylor coefficients in the new state variables about a fixed initial state are rational in $t$ with poles only at the two zeros of the unperturbed $U,W$. In fact all inversions at leading order use only these two affine functions and matrices constant in $t$. The implicit equations of Lemma~\ref{lem:series} show recursively that the coefficients are algebraic over the data and initial state. Here $b$ can be fixed at a generic nonzero algebraic value, or retained as a second variable near such a value, translating it to zero. Only positive powers of $\tau$ occur in the differential equations in the constant coordinates.

Fix $L=2(2d+2)-1$. The word $C_{2L}$ belongs to the $L$-th derived subgroup, by induction in pairs. For some regular masses its germ is nontrivial by Propositions~\ref{prop:A} and \ref{prop:B}. Indeed specialize first to the triangular limit in Lemma~\ref{lem:regular}, then move to small nonzero masses by holomorphic dependence for this one word. The substitution for $\sigma$ loses no identity, since its image for $\tau\ne0$ is open if $b$ varies. The loops are the two generators based at zero with the two roots near $1,-1$. Thus some finite jet detects the word. By Proposition~\ref{prop:jet} some matrix entry of a bracket in the $L$-th derived algebra is nonzero. Its nonvanishing contradicts Theorem~\ref{thm:jet} on the indicated chart. The necessary bound would be the same for every choice of coordinates and centre.

We spell out why the exception is algebraic. Work first over the algebraic closure of the rational function field of independent lengths squared and fixed coordinates. The finitely many geometric components, the initial equations of Lemma~\ref{lem:series} and their simple solutions at a general $z^0$ are defined over finite extensions after choosing $z^0$ algebraic. Such choices suffice by density in the open complex charts of the preceding calculation. Likewise choose the other centre coordinates algebraic. The nonzero entry is then a nonzero algebraic function of the data, with masses now indeterminate. Only finitely many coefficients, inversions and nonvanishings have been used. After clearing denominators and taking norms in a finite extension they persist off a proper algebraic set. The chart stays on its component: the simple implicit solution satisfies that component's equations identically, and polynomial identities in its coordinate ring persist after clearing the finitely many denominators in ideal membership. More explicitly one can take the irreducible component of the polynomial implicit system through the simple point, restrict to the open set where it is the sole component, and use the coordinate substitution there after clearing $X,\kappa$. Spread these varieties over a finite cover of the data space. After shrinking the base their fibres remain geometrically irreducible, by the theorem on geometric irreducibility after shrinking \cite[Tag 0559]{Stacks}. The finitely many components still cover the target fibres by the defining ideal identities, and the charts have full dimension. Taking the product of the nonzero tests for all components finishes the argument. For the original graph first restrict to the open set where the generic ranks and the grounding closures hold. Each omitted squared length satisfies a polynomial over the retained data whose leading coefficient stays nonzero after a further shrinking. On each connected component it therefore takes only one value. Reinstating the omitted bars selects entire components. The ground positions include the joints fixed by closure, so pulling the exclusions back to all starting coordinates and masses still gives a proper algebraic subset by dominance. All exceptions can be defined over $\Q$ by taking conjugates. In particular this applies at every algebraically independent choice. This proves also the negative assertion of Theorem~\ref{thm:main} for $d\ge3$.
\end{proof}
\section{Two degrees of freedom and several fixed joints}\label{sec:two}

Let $d=2$, let the linkage be coupled, and let bars lead to at least two fixed joints. Fixed joints without bars are omitted. Choose $r$ by Lemma \ref{lem:choice} and put $S=V\setminus(F\cup r)$. The closure of $F\cup r$ is $V$, so $d(V)=2$ gives
\[
|E|=2|S| .
\]
No bar joins $r$ to $F$, since $d(F\cup r)=2$. Nothing turns freely now. We choose special lengths instead.

\paragraph{Two trees.} If all fixed joints are identified to one vertex, the bars that do not end at $r$ form a graph on $S\cup\{F\}$. The bars that do not end at a fixed joint form a graph on $S\cup r$.

\begin{lemma}\label{lem:trees}
The set $E$ is the disjoint union of a spanning tree $U$ of the graph on $S\cup r$ and a spanning tree $Z$ of the graph on $S\cup\{F\}$.
\end{lemma}
\begin{proof}
Let $r_1(A)$ be the rank of $A\subset E$ in the graphic matroid on $S\cup r$, where bars that end at $F$ have rank $0$. Let $r_2(A)$ be the rank on $S\cup\{F\}$, where bars that end at $r$ have rank $0$. By the matroid union theorem \cite{NW,Ed} $E$ is the disjoint union of an independent set of the first and an independent set of the second matroid if and only if
\begin{equation}\label{eq:union}
|A|\le r_1(A)+r_2(A)\qquad\text{for all }A\subset E .
\end{equation}
The bars of $A$ with both ends in $S$ define a graph on $S$. For a component $C$ of it let $A_C$ be the set of bars of $A$ with an end in $C$, let $\varrho_C=1$ if one of them ends at $r$, and $\varphi_C=1$ if one of them ends in $F$; otherwise these numbers are $0$. Every bar of $A$ lies in one $A_C$, and
\[
r_1(A)+r_2(A)=\sum_C\bigl(|C|-1+\varrho_C\bigr)+\sum_C\bigl(|C|-1+\varphi_C\bigr).
\]
So it suffices that $|A_C|\le2|C|-2+\varrho_C+\varphi_C$. If $\varrho_C=\varphi_C=1$, this is $d(F\cup r\cup C)\ge2$, which holds because $F\cup r$ is stable. If only $\varphi_C=1$, it is $d(F\cup C)\ge1$, see \eqref{eq:one}. If only $\varrho_C=1$, it is the bound (i) for $C\cup r$. If both are $0$, it follows from (i) for $C$, and it is trivial for a single joint. Finally $|E|=2|S|$, and the ranks of the matroids are at most $|S|$. So both independent sets have $|S|$ elements and are spanning trees.
\end{proof}

All bars at $r$ belong to $U$, and all bars at fixed joints belong to $Z$. For $v\in S$ let $U(v)$ be the way from $r$ to $v$ in $U$, and $Z(v)$ the way from the ground to $v$ in $Z$. The first bar of $Z(v)$ starts at a fixed joint $f(v)$. For $e\in U$ let $x_e$, and for $e\in Z$ let $y_e$ be the difference along $e$ in the direction away from $r$ and from the ground, respectively. Then
\begin{equation}\label{eq:ways}
p_v^+=X+\sum_{e\in U(v)}x_e,\qquad p_v^-=p_{f(v)}^-+\sum_{e\in Z(v)}y_e\qquad(v\in S).
\end{equation}

\paragraph{Short bars.} We look for positions where all $x_e$, $e\in U$, and all $y_e$, $e\in Z$, are small. Then all joints are close to $r$ in the coordinate $p^+$ and close to a fixed joint in the coordinate $p^-$. The other coordinate of a bar $e\in U$ from $u$ to $v$ is
\begin{equation}\label{eq:otherU}
y_e=\begin{cases}p_{f(v)}^--\kappa+\sum_{Z(v)}y_{e'}&\text{if }u=r,\\[2pt] p_{f(v)}^--p_{f(u)}^-+\sum_{Z(v)}y_{e'}-\sum_{Z(u)}y_{e'}&\text{if }u\ne r,\end{cases}
\end{equation}
and for $e\in Z$ from $u$ to $v$
\begin{equation}\label{eq:otherZ}
x_e=\begin{cases}X-p_u^++\sum_{U(v)}x_{e'}&\text{if }u\in F,\\[2pt] \sum_{U(v)}x_{e'}-\sum_{U(u)}x_{e'}&\text{if }u\notin F.\end{cases}
\end{equation}
Call $e$ \emph{regular} if this difference does not become small, that is if $e$ ends at $r$ or at a fixed joint, or if $e\in U$ and $f(u)\ne f(v)$. For the other bars it is a sum of small terms with coefficients $\pm1$, over a non-empty set $W(e)$ of bars of the other tree, namely the bars that belong to a unique of the two ways.

\begin{lemma}\label{lem:order}
The bars can be ordered as $e_1,e_2,\dots$ such that the bars at $r$ and at fixed joints come first and such that for every bar $e$ that is not regular the set $W(e)$ contains a bar that comes before $e$.
\end{lemma}
\begin{proof}
Begin with the bars at $r$ and at fixed joints, continue with the other regular bars, and add bars that satisfy the condition as long as there are any. Suppose that a non-empty set $B$ of bars remains. Then $W(e)\subset B$ for $e\in B$. Since $B$ contains no bars at fixed joints, for $e\in B\cap U$ the bars $W(e)$ form a way between the ends of $e$ in $Z\cap B$ that does not touch the ground. For $e\in B\cap Z$ they form a way between the ends of $e$ in $U\cap B$ that avoids $r$. So $U\cap B$ and $Z\cap B$ have the same connected components. Such a component $C$ is a set of joints of $S$ on which $U\cap B$ and $Z\cap B$ are two disjoint trees. It contains $2|C|-2$ bars, against (i).
\end{proof}

Let $k(e)$ be the place of $e$ in this order. For a bar that is not regular let $k'(e)$ be the smallest $k(e')$ with $e'\in W(e)$, so $k'(e)<k(e)$. For regular bars let $k'(e)=0$. Choose numbers $b_e\ne0$ and a small $\vt$, and let the squared lengths be
\begin{equation}\label{eq:short}
a_e=\vt^{\,k(e)+k'(e)}\,b_e .
\end{equation}
Let $A_f=p_f^+$ and $B_f=p_f^-$ for the fixed joints, and let $\mathcal X$ and $\mathcal K$ be compact sets of complex numbers with $X\ne A_f$ for $X\in\mathcal X$ and $\kappa\ne B_f$ for $\kappa\in\mathcal K$ and all $f$.

\begin{lemma}\label{lem:sheet}
For small $\vt\ne0$ there are positions of the linkage with the squared lengths \eqref{eq:short} that depend holomorphically on $X\in\mathcal X$ and $\kappa\in\mathcal K$, with
\[
x_e=\vt^{k(e)}\hat x_e\ (e\in U),\qquad y_e=\vt^{k(e)}\hat y_e\ (e\in Z),
\]
where $\hat x_e,\hat y_e$ are holomorphic also at $\vt=0$. At $\vt=0$ the bar from $r$ to $v$ has $\hat x_e=b_e/(B_{f(v)}-\kappa)$, and a bar from a fixed joint $f$ has $\hat y_e=b_e/(X-A_f)$.
\end{lemma}
\begin{proof}
Insert \eqref{eq:otherU} and \eqref{eq:otherZ} into $x_ey_e=a_e$ and divide by the power of $\vt$ in \eqref{eq:short}. For $e\in U$ this gives $\hat x_e\,(\vt^{-k'(e)}y_e)=b_e$, for $e\in Z$ it gives $\hat y_e\,(\vt^{-k'(e)}x_e)=b_e$. At $\vt=0$ the second factor is a constant different from $0$, or $B_f-\kappa$, or $X-A_f$ if $e$ is regular. Otherwise it is $\pm\hat y_{e'}$ or $\pm\hat x_{e'}$ with the first bar $e'$ of $W(e)$, which comes before $e$. So at $\vt=0$ the equations can be solved one after another, and all $\hat x_e,\hat y_e$ are holomorphic and different from $0$ on $\mathcal X\times\mathcal K$. The matrix of derivatives is triangular with non-zero diagonal entries. The implicit function theorem gives the solution for small $\vt$.
\end{proof}

\paragraph{The first terms.} Let $f_1\ne f_2$ be two fixed joints with bars, let $h_i\in Z$ be a bar from $f_i$ to a joint $v_i\in S$, and let $g_i$ be the first bar of $U(v_i)$. It starts at $r$; let $n_i$ be its other end. Then $v_1\ne v_2$, because a joint with bars to two fixed joints cannot move. Let the masses be
\begin{equation}\label{eq:masses2}
m_r=1,\qquad m_{v_i}=\ve\,\vt^{-k(g_i)-k(h_i)}\quad(i=1,2),
\end{equation}
and zero for the other joints. For $\ve=0$ the joint $r$ moves uniformly, $X=X_0+qs$ and $\kappa=\kappa_0+ws$ with $q=X'$, $w=\kappa'$. The functions
\begin{equation}\label{eq:J}
y_i=(\kappa-B_{f(n_i)})\,q-(X-A_{f_i})\,w\qquad(i=1,2)
\end{equation}
are constant along this motion. Let the line $s\mapsto(X,\kappa)$ avoid the values $\kappa=B_f$ at the times $s_i$ with $X(s_i)=A_{f_i}$. Let $C_{i-1}$ be the return map of a curve that leads from $s=0$ to the neighbourhood of $s_i$, once round $s_i$ on a small circle, and back, such that $(X,\kappa)$ stays in $\mathcal X\times\mathcal K$. For $\ve=0$ it is the identity.

\begin{proposition}\label{prop:C}
For $i=1,2$ one has $C_{i-1}=1+\ve\br\cdot{c_{i-1}}+O(\ve^2)$ with
\[
c_{i-1}=-2\pi i\,b_{g_i}b_{h_i}\,\frac{q^2w^2}{y_i^3}+O(\vt).
\]
For every $j$ there are arbitrarily small $\ve,\vt\ne0$ with $C_j\ne1$.
\end{proposition}
\begin{proof}
The perturbation of the Lagrangian is $\frac12\sum_lm_{v_l}\,p_{v_l}^+{}'\,p_{v_l}^-{}'$. By \eqref{eq:ways} $p_{v_l}^-=B_{f_l}+y_{h_l}$, because $h_l$ is the way from the ground to $v_l$. So by \eqref{eq:h}
\[
\ve\,c_{i-1}=-\frac12\sum_{l=1}^2m_{v_l}\oint\Bigl(q+\sum_{e\in U(v_l)}x_e'\Bigr)\,y_{h_l}'\,\dd s ,
\]
and the integral of $q\,y_{h_l}'$ is zero. Among the bars of $U(v_l)$ only $g_l$ ends at $r$, so it comes first in the order. By Lemma \ref{lem:sheet} and \eqref{eq:masses2}
\[
c_{i-1}=-\frac12\sum_{l=1}^2b_{g_l}b_{h_l}\oint\Bigl(\frac1{B_{f(n_l)}-\kappa}\Bigr)'\Bigl(\frac1{X-A_{f_l}}\Bigr)'\dd s+O(\vt).
\]
For $l\ne i$ the integrand is holomorphic inside the curve. For $l=i$ write $X-A_{f_i}=q(s-s_i)$. The integral is
\[
-\frac{2\pi i}q\,\frac{\dd}{\dd s}\,\frac w{(B_{f(n_i)}-\kappa)^2}\Big|_{s=s_i}=\frac{4\pi i\,w^2}{q\,(\kappa(s_i)-B_{f(n_i)})^3}=\frac{4\pi i\,q^2w^2}{y_i^3},
\]
since $y_i=(\kappa(s_i)-B_{f(n_i)})\,q$.

From the Lagrangian $\frac12X'\kappa'$ one gets $\br Xw=\br\kappa q=2$, and the other brackets of $X,\kappa,q,w$ are zero. So $\br q{y_1}=-2q$, $\br w{y_1}=2w$, and
\[
y_2=y_1+(A_{f_2}-A_{f_1})\,w-(B_{f(n_2)}-B_{f(n_1)})\,q .
\]
Since $A_{f_1}\ne A_{f_2}$, Lemma \ref{lem:fib} applies to the limits of $c_0,c_1$ for $\vt\to0$. The functions $c_{j+1}=\br{c_j}{c_{j-1}}$ converge together with their derivatives. So for given $j$ the function $c_j$ is not constant if $\vt$ is small. The coefficient of the lowest power $\ve^{F_{j+1}}$ in $C_j-1$ is $\pm\br\cdot{c_j}$, and it is not zero.
\end{proof}

\begin{proof}[Rational exclusion for $d=2$ and at least two fixed joints]
Let $\Pi$ be the set of the following parameters: $\vt$ with $0<|\vt|<\vt_0$, the numbers $b_e$ and the positions of the fixed joints in small balls, $\ve$ with $|\ve|<\ve_0|\vt|^M$, a number in a small ball around $1$ by which the mass of $v_2$ in \eqref{eq:masses2} is multiplied, and for the joints different from $r,v_1,v_2$ masses $\ve\hat m_v$ with $|\hat m_v|<1$. Take $M$ larger than both exponents $k(g_i)+k(h_i)$ in \eqref{eq:masses2}. The domain is connected and the mass perturbations are uniformly small, even as $\vt\to0$. By Lemma \ref{lem:sheet} all joints of $S$ have bounded coordinates on $\mathcal X\times\mathcal K$, so for small $\vt_0,\ve_0$ the maps $C_0,C_1$ are defined on a fixed polydisc and as close to the identity as Proposition \ref{prop:maps}(a) requires. Therefore all $C_j$ are holomorphic functions of the parameters in $\Pi$. By Proposition \ref{prop:C} the parameters with $C_j=1$ form a proper analytic subset of $\Pi$ for each $j$, so all these sets together have measure zero.

For fixed $\vt$ the other parameters determine the squared lengths, the positions of the fixed joints and the masses, and conversely. Hence almost all parameters in $\Pi$ belong to data in which the squared lengths, the positions of the fixed joints and the ratios of the masses are algebraically independent over $\Q$. Choose such parameters outside all the sets $\{C_j=1\}$, and multiply all masses by a number that is algebraically independent of the others. This changes $K$ by a constant factor only. By Proposition \ref{prop:maps}(b) this linkage with generic data has no complete set of rational first integrals. By Lemma \ref{lem:conj} the same holds for all generic data.
\end{proof}

\begin{proof}[Positive cases of Theorem \ref{thm:main}]
It remains to show that $K$ and $\ell$ are sufficient in the cases (a) and (b). For $d=1$ this is clear. If the linkage is thrown or attached to only one fixed joint, the rotations preserve $K$, so $\ell$ is a first integral. On each tangent space $K$ is a non-degenerate quadratic form in the velocities, and $\ell$ is a linear form that is not zero. So $K$ and $\ell$ are independent for $d=2$.
\end{proof}

\section{Meromorphic integrals on a linkage surface}\label{sec:surface}

The two trees used above changed lengths and masses. A field automorphism transports rational functions. To handle meromorphic functions on a fixed surface we prove that a rational function of the direction, constant along the geodesics, already has rational position coefficients.

\begin{theorem}\label{thm:surface}
On any component in Section~\ref{sec:two} with generic data, every meromorphic geodesic first integral rational in the velocity direction is rational on the projectivized tangent bundle. Every meromorphic first integral on the full regular phase space is a meromorphic function of $K$.
\end{theorem}

\paragraph{A criterion on a surface.}
Consider a smooth algebraic surface with a rational quadratic metric, regular and nondegenerate on a dense open set. Take a normal projective completion, allowing degeneracies and poles. Write a first integral as a rational function of the slope in rational coordinates, with meromorphic coefficients on the regular open set. We normalize one nonzero coefficient of the coprime pair to one. Under a change of coordinates the slope changes by a fractional linear transformation. Thus to extend the coefficients we may use any analytic coordinates at a general point of a boundary curve, also allowing meromorphic changes of the velocity frame invertible off the curve.

\begin{lemma}\label{lem:boundary}
The coefficients are rational if along each omitted divisor one of the following holds at general smooth points, with local boundary $x=0$.
\begin{enumerate}
\item The metric is holomorphic, with determinant vanishing simply or nonvanishing.
\item The metric multiplied by $x^2$ is holomorphic and nondegenerate and the boundary is null for this product.
\item In the differentials $dR=-dx/x,dy$ the metric has holomorphic coefficients with constant nonsingular diagonal value at $x=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
In the first case write the metric as $A\,dx^2+2B\,dx\,dy+C\,dy^2$, $\Delta=AC-B^2$. Work at energy $1/2$ with $x$ as time. The Hamiltonian for $(y,p_y)$ is
\[
 -p_x=-\big(Bp_y\pm\sqrt{\Delta(C-p_y^2)}\big)/C.
\]
This follows by solving for $p_x$ in the energy equation and restricting the canonical one-form. If $C$ vanishes along the divisor and $\Delta$ has a simple zero there, then $B$ vanishes there too and $C$ has a simple zero. In both cases of simple degeneracy the equations become regular in $\sqrt x$ for general $p_y$, since the Hamiltonian acquires the factor $2\sqrt x$. At a nondegenerate point use the branch with nonzero transverse velocity, by the implicit function theorem. Transport to a fixed nearby regular section therefore extends values meromorphically with this possible square root. Interpolate at finitely many generic $p_y$ to recover the normalized coefficients. Indeed the slopes vary on an open set, and for the minimal degrees of numerator and denominator cross multiplication at more points than their degree sum determines the pair up to scale. Single-valuedness descends the resulting quotients through the square root.

For the other two cases we give a useful elementary argument with jets. Suppose a direction coordinate $w$ has invariant graph $w=0$, and in the time $x$ the equations read
\[
 x\,dy/dx=O(w),\qquad x\,dw/dx=(b+x a(x,y))w+O(w^2)
\]
with holomorphic right sides and constant $b\in\Z$. Expand the integral as $\sum_{j\ge j_0}f_j(x,y)w^j$ over the field of meromorphic functions on the punctured base. Then
\[
 x\partial_x f_j+j(b+xa)f_j=G_j ,
\]
where $G_j$ uses only lower coefficients and their $y$ derivatives. Successive multiplication by $x^{jb}\exp(j\int_0^x a(t,y)\,dt)$ and integration show meromorphic extension. Indeed at general $y$ the right side after multiplication and division by $x$ has a finite principal part, and the residue vanishes by single-valuedness. The integration constant is meromorphic by evaluation on a regular slice. A finite initial segment determines the rational function by the same cross multiplication argument, even if it has a pole at $w=0$.

In the second case use the two transverse null foliations of the regular product metric as coordinates, keeping the boundary as $x=0$. Then the original metric is $2x^{-2}H(x,y)\,dx\,dy$ with $H$ a unit. For $w=dy/dx$ the second equation is
\[
 x\,dw/dx=(-2+x H_x/H)w-x(H_y/H)w^2.
\]
In the third case put $v=dy/dR$. The Christoffel symbols in $R,y$ vanish to order $x$, so $x\,dy/dx=-v$ and $dv/dx=G(x,y,v)$ with $G$ holomorphic. There is a family of solutions analytic at $x=0$ with $y(0)=a$, $v(0)=0$. Indeed substitute $v(x)=\int_0^x G(t,y(t),v(t))\,dt$ into $y=a-\int_0^x v(t)\,dt/t$. The resulting two integrals are a contraction on a small disc, since both differences have the factor of its radius. Use the inverse of $a\mapsto y(x,a)$ as new position coordinate and subtract the graph value of $v$ from $v$. This gives the jet equations with $b=0$.

For precision, in extending a coefficient by integration one can work off the zeros of finitely many holomorphic functions of $y$ (leading denominators and interpolation minors). The isolated missing points are removable for meromorphic extension by Hartogs' theorem. Equivalently one can propagate extension along a smooth divisor as follows. On a transverse circle free of poles the negative Laurent coefficients depend holomorphically on the base. Where extension holds, their Hankel matrix has finite rank since there are only finitely many principal parts inside the circle. Baire's theorem and the identity theorem give a common finite rank bound throughout this base disc. A linear recurrence over the meromorphic base field then sums the negative tail to a rational function of $1/x$. This propagates extension using overlapping circles, omitting only isolated base points where whole fibres are polar. Normality gives meromorphic extension across the finitely many remaining points of the projective surface, and meromorphic functions there are rational by Chow's theorem applied to their graphs.
\end{proof}

\paragraph{Finite configurations.}
Use the normalization of the closure in $(\mathbb P^1)^E$ given by the individual bar coordinates $x_e$. This is an embedding on the finite torus since $y_e=a_e/x_e$ and summing along paths recovers all positions. A fixed joint is taken as origin. The finite surface is smooth by genericity. The metric determinant has reduced zeros for generic masses. To see this, write $a_v=dp_v^+$ and $b_v=dp_v^-$ on the tangent plane. At no finite point does $\det(\sum m_v a_v b_v)$ vanish identically in the masses, where products denote quadratic forms. Otherwise the nonzero forms would be proportional squares, since the projective conic of squares contains no line. Take a common null direction. Its velocities at every joint have product zero. Starting at a fixed joint and following bars shows that every velocity is zero, since the two components of a relative velocity along a bar are proportional with nonzero factor.

Over the position function field the quadratic determinant polynomial in the masses is square-free. Indeed at $r$ the two differentials are independent, whereas a moving neighbour of the ground gives a nonzero rank-one form. Its linear cross coefficient with the term at $r$ is nonzero, as seen at a generic real placement by definiteness, and hence on every generic component by Lemma~\ref{lem:real}. In the two masses the coefficient of the neighbour's square is zero, precluding a square. Together with the absence of a common positional factor this proves reducedness on the product, hence on the generic mass fibre by localization and characteristic zero. This verifies the first case of Lemma~\ref{lem:boundary}.

\paragraph{Boundary curves.}
Use pole order along such a curve as size, and use the counts $r_c^\pm,f_c$ of Lemma~\ref{lem:sizes}, whose counting proof needs no choice of rods. Their sum $\sum f_c$ is two. There is at least one nonzero scale, and each costs at least one dimension for scaling. Since normalization is finite, some bar coordinate must vary on the curve. Its two differences have size zero and nonconstant residues, so $f_0\ge1$. This is the reason for compactifying the individual bars. Thus there is only one nonzero scale, of cost one, and $f_0=1$. Interchange signs if necessary so that only plus coordinates have poles.

Here the count includes differences of nonadjacent vertices. In particular a minus difference can only have order zero or the common positive order of vanishing, and a plus difference can only be bounded of order zero or have the opposite pole order. Otherwise an additional nonzero scale would enter the count, even if it had no bar. Let $X$ be one growing plus coordinate, $x=1/X$. Partition the vertices into classes of bounded plus difference and, separately, into classes of vanishing minus difference. In each take a representative, preferring fixed joints and using the vertex of $X$ for its plus class. Use the variables
\[
 p_v^+=X\alpha_{[v]}+\xi_v,\qquad
 p_v^-=\eta_{(v)}+x\zeta_v.
\]
Here brackets and parentheses denote the two classes. Offsets $\xi,\zeta$ vanish at the respective representatives, and the finite plus class has $\alpha=0$. The class of $X$ has $\alpha=1$. For a finite bar the two plus classes coincide, and for a growing bar its two minus classes coincide. Consequently the full equations are
$\xi_e(\eta_e+x\zeta_e)=a_e$ and $(\alpha_e+x\xi_e)\zeta_e=a_e$, respectively. The first $\xi$ on a bounded class is measured relative to the chosen origin, so the prescribed ground values are retained. At $x=0$ the leading equations are
\[
 \alpha_e\zeta_e=a_e\quad(e\in E_+),\qquad
 \xi_e\eta_e=a_e\quad(e\in E_0),
\]
with differences taken along bars and $E_+$ the bars of positive scale. These are independent systems with the first scaling fixed. Their total remaining dimension is one. The varying finite bar gives a local parameter $z$ on this solution curve, since the residue field of the divisor has transcendence degree one and we are in characteristic zero. Use this bar itself, including at nonzero $x$, as the parameter. The implicit function theorem gives analytic coordinates $x,z$ at its general points. Indeed the displayed substitution is birational off $x=0$, and the graph of the new variables has the given divisor as centre with nonconstant residue $z$. At the resulting smooth divisor its local discrete valuation ring must be the original one, since one dominates the other inside the same function field. In particular $x$ is a uniformizer. Equivalently the two normal models are isomorphic on neighbourhoods of the generic points of these divisors, since the rational coordinates and inverse coordinates are regular in this same local ring.

Write the resulting expansions as
\[
 p_v^+=\alpha_v/x+u_v(z)+O(x),\qquad
 p_v^-=b_v(z)+x c_v(z)+O(x^2),
\]
where $\alpha_v$ is constant since the normalized first system has dimension zero. If some growing vertex has $b_v'\ne0$, then $\sum m_v\alpha_v b_v'\ne0$ by genericity. Thus $x^2g$ has a nonzero mixed entry and vanishing $zz$ entry on the boundary, as in case two of the lemma. In detail the limiting $xx$ entry of $x^2g$ is $-\sum m_v\alpha_v c_v$, its mixed entry is $-\sum m_v\alpha_v b'_v/2$ and its $zz$ entry is zero. All the leading systems and differentiations can be taken over the algebraic closure of the length and ground field, before choosing masses.

\paragraph{The cylindrical case.}
It remains to suppose that $b_v$ is constant at every growing vertex. We show that $c_v$ is constant there too. The following observation about linear forms handles possible dependencies of the finite bar coordinates.

Let $L_i(u),M_i(b)$ be nonzero linear forms in two disjoint lists of independent variables. Consider a minimal dependence of the differentials of $L_iM_i$ over the rational function field, with coefficients $k_i$. If a vector $(\dot u,\dot b)$ annihilates these differentials, then
\[
 \dot L_i/L_i=-\dot M_i/M_i=\lambda
\]
with the same $\lambda$ for every member. Indeed differentiate the dependence in an arbitrary direction and evaluate it on the given vector. The terms differentiating $k_i$ vanish, and the result is a second relation with coefficients $k_i\dot L_i/L_i$ after changing the sign of the first list of test directions. Minimality proves the assertion.

Apply this observation to the second leading system with variables $\xi,\eta$ at $x=0$, including ground coordinates except the origin, omitting prescribed zeros and repetitions. The variables here are generic: the independent bar products and ground coordinates leave one free variable, and a finite bar varies. More precisely the residue entries with the prescribed equalities removed have transcendence degree at least the number of independent products plus the number of free ground coordinates plus one. The count $f_0=1$ makes this the number of variables. Fixing the origin means using ground differences, which remain algebraically independent. Adjoin products of ground plus and minus coordinates spanning the ground differentials up to the common scaling. For instance take all products using one chosen nonzero ground plus or one chosen nonzero ground minus, counting their common product once. These and the finite bar products are independent by dominance. If $b_v$ is constant on the curve and is not itself prescribed, multiply its variable by the chosen ground plus coordinate. Its differential lies in the span of the indicated product differentials. Indeed it annihilates the tangent with ground fixed and also the common scaling. Moreover the coefficients are constant along the curve: the test product is algebraic over these products by the differential criterion, so differentiate its separable minimal polynomial. With the test coefficient fixed to one the other coefficients are rational expressions in the test and the independent products, all constant along this curve. The minimal relation including this test has $\lambda=0$ on the tangent, since its ground plus factor is fixed. Thus each finite bar occurring with nonzero coefficient in it has both leading differences constant along the curve.

At first order in $x$, the change of the finite product $\xi_e\eta_e$ is $-\xi_e\zeta_e$ by the full bar equation. Here $\zeta_e$ at zero is constant by the first leading system. For all the bars just identified these changes are constant. Applying the differential relation to this first variation proves constancy of the first correction of $\eta_{(v)}$. The representative offsets $\zeta_v$ are constant as well, proving the claim about $c_v$.

In $dR=-dx/x,dz$ the limiting metric is now
\[
 -\sum_v m_v\alpha_v c_v\,dR^2 +\sum_v m_v u_v'b_v'\,dz^2 .
\]
The mixed entry vanishes because $b'_v=c'_v=0$ on the growing vertices and $\alpha_v=0$ on the others. The first coefficient is nonzero. To verify this without a sign assumption on complex positions, vary the leading offsets $\zeta_v$ by adding one at every growing vertex and zero elsewhere, then renormalize them by subtracting the representative's increment within each minus class. This variation is available because the normalized $\alpha,\zeta$ are independent coordinates over the finite system before prescribing the positive-scale products: their map to these products is dominant of relative dimension zero. There is a bar from a growing to a finite vertex. In the linearized finite equations the change is compensated by adding the representative's increment to the first correction of each $\eta$, keeping the first corrections of $\xi$ unchanged. Indeed the total minus correction then changes by the same amount at both ends of every finite bar. The ground remains fixed. The variables of the finite system, including the ground, are independent of the normalized $\alpha,\zeta$ before the two sets of products are prescribed. We may differentiate the first correction at fixed $z$, or leave the bar parameter free. The first corrections are unique up to tangent, which has zero minus component at every growing vertex. Thus the $c_v$ there change by one, proving that they cannot vanish identically in the data. Independence of masses gives the assertion.

Finally each component of the finite bars on the bounded plus class meets the ground. Otherwise a common translation of its $\xi$ coordinates would give a second tangent to the finite system, independent of the one changing a bar. If $u_v'b_v'$ vanished for every bounded vertex, the same propagation from the ground as at finite positions would make every such velocity zero. Within a growing class all finite bars have constant minus difference and hence constant plus difference. This contradicts variation of a finite bar. The second coefficient is therefore nonzero at general points by genericity of the masses. A local change of $z$ makes it constant. This is case three of Lemma~\ref{lem:boundary}.

\begin{proof}[Conclusion of Theorem~\ref{thm:surface}]
The first assertion follows from the lemma. Expand any meromorphic first integral after multiplying velocities by a scalar $\lambda$, at $\lambda=0$. Each Laurent coefficient $F_j$ is a homogeneous rational function of velocities of degree $j$ with meromorphic position coefficients, and a first integral by homogeneity of the geodesic equation. This follows by division of two convergent Taylor series at the zero section. Thus $F_j^2/K^j$ is a rational first integral by the first assertion. An independent rational integral together with $K$ would be a complete commuting pair. Hence this degree-zero quotient is constant by Theorem~\ref{thm:main} and velocity dilation. A nondegenerate binary quadratic has two distinct linear factors over the algebraic closure, so the odd coefficients vanish and the even ones are constant multiples of $K^{j/2}$. This proves differential dependence. Over every nonzero value of $K$ the smooth affine quadrics in the velocities are connected. At zero use a nonzero complex null vector to obtain a submersion chart, whose meromorphic function of $K$ agrees with the others off zero. This gives the global assertion.
\end{proof}

\begin{theorem}\label{thm:primitive}
On the surfaces of Theorem~\ref{thm:surface}, let $X$ be the geodesic vector field. If $X^mF=0$ for a meromorphic function and some positive integer $m$, then $F$ is a meromorphic function of $K$. In a product with any other geodesic flow every meromorphic integral depends on this factor only through $K$.
\end{theorem}
\begin{proof}
It suffices first to exclude $XT=1$. Taking the degree minus one coefficient under velocity dilation preserves this equation since $X$ increases degree by one. Thus we can take $T$ homogeneous of degree minus one and rational in velocities, with meromorphic coefficients. We show that these coefficients are rational on the surface.

In the first case of Lemma~\ref{lem:boundary} the same transport works after subtracting elapsed time. In the clock $x$ that time has derivative
$\pm\sqrt{\Delta/(C-p_y^2)}$ at the chosen energy, by Hamilton's equation for $x$. It is regular on the indicated cover for general $p_y$. Interpolate $\dot x T$ in the slope, restricting to transverse vectors. In the second case put $f=\dot x T$ and $w=dy/dx$. Along the slope equation of the lemma,
\[
 x\,df/dx=(2-xH_x/H)f+x .
\]
In the third case put $f=\dot R T$ and use the shifted slope of the proof there. Then $x\,df/dx=-1+O(x) f$, where the coefficient of $f$ is holomorphic in the base and slope, by the Christoffel estimate. In both cases the triangular coefficient equations of the lemma now have a meromorphic source and the diagonal exponent changes by an integer. The same integration and interpolation prove rationality.

A rational identity $XT=1$ transports by the field automorphism of Lemma~\ref{lem:conj} to a component through a generic real placement with positive masses. The real configuration component there is compact, since paths to the fixed joints bound the positions and the generic fibre is smooth. On a compact positive energy band the geodesic flow preserves finite Liouville measure. Almost every regular initial state returns to a neighbourhood where $T$ is bounded. But the identity continues $T$ along each such orbit by adding elapsed time, a contradiction. Poles can be ignored here since meromorphic identities continue along the real analytic orbit from a regular starting point. If $m>1$ is minimal, $(X^{m-2}F)/(X^{m-1}F)$ would be such a $T$.

For a product, multiply just the other velocities by $\lambda$. With $Y$ the other geodesic field, the scaled equation is $(X+\lambda Y)F(\lambda)=0$. Its Laurent expansion has finitely many negative terms at generic points by division at the zero section. Each coefficient is killed by some power of $X$, since $X,Y$ commute. For generic fixed remaining variables it is meromorphic on the whole chosen factor. Thus its differential there is proportional to $dK$. Convergence of the germs gives the same identity for the original integral. Connected fibres and sections as in Theorem~\ref{thm:surface} give joint meromorphic descent.
\end{proof}

\begin{corollary}\label{cor:velocity}
On the same surfaces add any meromorphic potential and closed meromorphic magnetic form on the regular configuration locus. A meromorphic first integral rational in velocities with meromorphic position coefficients away from the poles is a rational function of $H=K+V$ with constant coefficients. Polynomial dependence on velocities gives a polynomial in $H$.
\end{corollary}
\begin{proof}
The highest term in the Laurent expansion under velocity dilation at infinity is a geodesic first integral. Indeed the canonical bracket with $K$ increases degree by one, the magnetic term preserves degree and the potential term lowers it. The leading integral extends over any omitted polar curves inside the regular configuration locus. At a general point of such a curve choose transverse velocities and flow to a regular neighbouring section with the geodesic field. This gives meromorphic extension there by interpolation in the two velocity variables. The exceptional points are filled by meromorphic Hartogs extension. Thus by Theorem~\ref{thm:surface} the leading term is a constant times an integral power of $K$. Subtract that power of $H$ with this coefficient and iterate. The differential wedge with $dH$ vanishes to every order at infinity. At any general position a velocity line through zero has $H=a t^2+V$, $a\ne0$. The smooth affine conics are connected, so the rational restriction is even and thus rational in $H$. These functions agree between positions by the differential identity on the base and continuation. The polynomial assertion follows on the same line.
\end{proof}

\section{Forces, several parts and bodies}\label{sec:forces}
\paragraph{Leading terms.} Let $L\supset\C$ be a field of finite transcendence degree with a valuation that is trivial on $\C$ and has the value group $\Z$, and let its residue field $k_0$ have the transcendence degree $\trdeg L-1$. In the examples $L$ consists of rational functions on a variety, and the value is the order in a small parameter. Fix an element $\varpi$ of value $1$. An element $f\ne0$ of value $m$ has the \emph{leading term} $f^0\varpi^m\in k_0(\varpi)$, where $f^0\in k_0$ is the residue of $f\varpi^{-m}$.

\begin{lemma}\label{lem:lead}
Let $\cA\subset L$ be a field that contains $\C$ and has the transcendence degree $N$. It contains $N$ elements with algebraically independent leading terms. If $\cA$ contains elements of value different from $0$, then $N-1$ of them can be chosen with the value $0$.
\end{lemma}
\begin{proof}
Let $k'$ be the residue field and $\Gamma'\subset\Z$ the value group of $\cA$. Abhyankar's inequality \cite{Ab} for the extension $L/\cA$ says
\[
\trdeg(k_0/k')+\operatorname{rank}(\Z/\Gamma')\le\trdeg(L/\cA)=\trdeg k_0+1-N .
\]
If $\Gamma'=0$, the rank is $1$. So $\trdeg k'\ge N$, and there are $N$ elements of value $0$ with algebraically independent residues. If $\Gamma'\ne0$, then $\trdeg k'\ge N-1$. Take $N-1$ elements of value $0$ with algebraically independent residues and one element of value different from $0$. A relation between the leading terms splits into its homogeneous parts with respect to $\varpi$. So they are algebraically independent.
\end{proof}

\paragraph{Isotropy.} Let functions $f_1,\dots,f_N$ depend on a parameter $\delta$, let them converge for $\delta\to0$ together with their differentials to functions $f_i^0$, and let $\omega_\delta$ be $2$-forms that converge to a form $\omega_0$. If the common level sets of the $f_i$ are isotropic for $\omega_\delta$, $\delta\ne0$, then those of the $f_i^0$ are isotropic for $\omega_0$ at all points where the differentials of the $f_i^0$ are independent, because there the tangent spaces converge.
\begin{proof}[Proof of Theorem \ref{thm:forces} for rational first integrals]
Suppose that $K+V$ has a complete set of rational first integrals, and let a maximal set of $N$ of them be independent. Let $L$ be the field of rational functions on the phase space with the valuation $-\deg$, where $\deg$ is the degree in the velocities. The leading term $f^\tp$ of a polynomial $f$ in the velocities is the sum of its terms of the highest degree, and $(f/h)^\tp=f^\tp/h^\tp$. The residue field consists of the functions that are homogeneous of degree $0$ in the velocities, so its transcendence degree is $\trdeg L-1$. By Lemma \ref{lem:lead} there are functions $f_1,\dots,f_N$ of the first integrals with algebraically independent $f_i^\tp$. The canonical bracket lowers degree by one and the magnetic correction, containing two velocity derivatives, lowers it by two. So $\br{K+V}{f_i}=0$ implies $\br K{f_i^\tp}=0$.

Let $S_\delta$ divide all velocities by $\delta$, and let $\omega$ be the symplectic form of $K$. Then
\[
\delta^{\deg f_i}\,f_i\circ S_\delta=f_i^\tp+O(\delta),\qquad \delta S_\delta^*(\omega+B)=\omega+\delta B .
\]
The common level sets of the functions on the left are isotropic for $\omega+\delta B$, and so are those of their limits $f_i^\tp$. Hence $K$ has a complete set of rational first integrals, against Theorem \ref{thm:main}.
\end{proof}

\begin{proof}[Meromorphic assertion with forces]
On the contours of the finite test, choose the centre generically, preserving the nonzero bracket. The phase coordinates have convergent Laurent expansions with finite principal parts in $\tau$. The first coefficient of each rational polar denominator is a nonzero rational function of $t$ for generic centre since the nonzero-scale chart is open. Deform the two loops to avoid the finitely many additional zeros without changing their free homotopy classes with base point fixed. Scale the unit of time by $\zeta=\tau^N c$. This multiplies the potential by $\zeta^2$ and the magnetic form by $\zeta$ after constant rescaling of the action. All derivatives and coordinate changes used have finite pole order along the contours. Choose $N$ large enough for the new terms to vanish at $\tau=0$. If complete families existed, Theorem~\ref{thm:jet} would apply with the added parameter $c$. Its derived word identities would specialize to $c=0$, contrary to the same test, performed with $L=2(2d+3)-1$ from the outset. One may also fix $b$ after choosing it generically and keep the original bound. In this last argument the nonzero jet uses only $\tau$ and state derivatives: a nonzero analytic coefficient in $b$ remains nonzero at generic fixed $b$.
\end{proof}
\subsection{Forces on an algebraic open set}\label{sec:forcesopen}
An irregular singularity of a force at infinity can destroy the
Taylor expansion in the parameter of the finite test. We can
apply that test to the geodesic equation alone.

\begin{theorem}\label{thm:openset}
Under Theorem~\ref{thm:mero}, outside the same proper algebraic
exception, take any dense Zariski open subset of the regular
configuration space. On it let $V$ be holomorphic and $B$ a
closed holomorphic two-form. There is no complete meromorphic
family on the resulting phase space. The excluded algebraic
set of data is independent of the open subset and of $V,B$.
\end{theorem}
\begin{proof}
Take the two geodesic return germs of Section~\ref{sec:jets}.
Their group is not solvable. Indeed its unipotent linear parts
would bound the derived length by $2D_*-1$ in the solvable case,
contrary to the nonzero test on a finite jet. Thus for $p$
as in the proof of Theorem~\ref{thm:jet} no set $S(j)$ there
is trivial as a set of germs.

Shrink the allowed configuration space further to a principal
open set on the chosen component. Choose a generic centre and
deform the two contours to avoid the zeros of the first nonzero
coefficient of the defining polynomial along the unperturbed
paths in the rescaled time. This coefficient is rational in
that time. It is nonzero for a generic centre since the chart
at nonzero scale is open. In more detail, substitute the initial
variables and the convergent expansions along the paths. The
leading coefficient after removal of the parameter power
is obtained by finitely many Taylor operations on the algebraic
position chart along the limiting straight motion. One can use
the first nonzero coefficient in the chart variables before
solving the equations, since the limiting state flow in the
constant coordinates is the identity. Changing the centre on
a smaller open set and deforming paths within their original
continuation domains preserves the germ identities and their
failure by analytic continuation. The geodesic paths therefore
stay in the chosen open set for a fixed smaller state polydisc
and sufficiently small nonzero scales. Here and below take
$\tau\ne0$ and $b\ne0$ in the notation of Section~\ref{sec:jets}.

Use the uniform estimate there for all the sets $S(j)$,
leaving slack for a small perturbation of the generators.
For each $j$ the parameters for which $S(j)$ is trivial on
the smaller polydisc lie in a proper analytic subset. Indeed
one nonzero state Taylor coefficient of a word suffices to
contain that subset in a proper zero set. Choose and now
\emph{fix} nonzero scales outside their countable union.

The resulting family of continuation paths over the closed
smaller state polydisc lies in a compact subset of the regular
domain. Measure time in a unit $\zeta$. On this compact family
the equations with $\zeta^2 V$ and $\zeta B$ depend holomorphically
on $\zeta$ at zero. The return maps and their inverses do also,
and remain small enough for the same uniform estimate. For
$\zeta\ne0$ velocity dilation identifies the scaled system
with the given one up to a constant symplectic factor. If a
complete family existed, for each small nonzero $\zeta$ the
late words would commute by the local translation argument.
Some $S(j)$ would then be trivial. Baire's theorem now in
$\zeta$ alone and the identity principle give one such identity
at $\zeta=0$, contradicting the fixed choice of scales.
\end{proof}

\begin{corollary}
The meromorphic exclusions of Theorems~\ref{thm:main}
and~\ref{thm:openset} also exclude complete families of local
first integrals algebraic over the respective field of global
meromorphic functions.
\end{corollary}
\begin{proof}
Differentiate the monic minimal polynomial of each such integral
along the motion. The differentiated polynomial has smaller
degree and the same root. Hence its coefficients vanish, so
every original coefficient is a global first integral.
At a generic point the roots are simple. The common kernel of
the coefficient differentials is therefore contained in that
of the given branches, and is isotropic if the latter is.
This would give a complete global family.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:parts}]
If all coupled parts satisfy (a) or (b), the sets of Theorem \ref{thm:main} for the parts together form a complete set; if there are thrown parts, the momenta of their centres of mass are added. Conversely, let one part satisfy neither (a) nor (b). The proofs above give a component of its configuration space and data for which the maps $C_j$ of this part are all different from the identity. The data of the other parts can be chosen such that the data of the whole linkage are generic. Start the other parts so slowly that their motion is holomorphic for all complex times in a disc that contains the curves used for the first part. Then the return maps of the other parts are the identity, and the maps of the whole linkage are $C_j\times1$. By Proposition \ref{prop:maps}(b) the whole linkage has no complete set of rational first integrals, and by Lemma \ref{lem:conj}, whose proof does not use that the linkage is coupled, this holds for all generic data.

For the meromorphic converse suppose first that a part has $d\ge3$. In the finite test keep the other velocities and positions in a small chart about rest. Their free time is $\tau t$ and their returns are the identity. Their equations in this time are analytic with a factor $\tau$ and rational Taylor coefficients in $t$. The same proof applies, using the full phase dimension in the derived length bound, since arbitrarily deep words on the chosen part remain nontrivial.

For a two-dimensional excluded part Theorem~\ref{thm:primitive} shows that all differentials restrict to multiples of $dK$ there. Their common kernel therefore contains a hyperplane in a symplectic four-space and cannot be isotropic.
\end{proof}

\begin{proof}[Proof of Corollary \ref{cor:bodies}]
A body that turns about a pin on the ground is attached to a fixed joint, and the linkage is coupled if its moving bodies are connected by pins that are not on the ground. Replace each body $B$ by a rigid linkage. Its joints are the pins of $B$ and two further joints $u_B,u_B'$. Its bars are $u_Bu_B'$ and the bars from each pin of $B$ to $u_B$ and $u_B'$. They are independent, and the joints of $B$ that are not on the ground are connected by bars between them. Give masses to all joints, and let the mass of a pin that joins several bodies belong to one of them. The mass, the centre of mass and the moment of inertia of $B$ are functions of the masses and positions of its joints. Already the masses and positions of $u_B$ and $u_B'$ suffice to prescribe these four numbers in an open set. So the parameters of the bodies are the images of the positions and masses of all joints under a dominant map that is defined over $\Q$. If they are algebraically independent, there is a system of complex positions and masses of the joints that has these images and is algebraically independent too.

On a component of the configuration space of the linkage of bars with at least one pin per body the positions of $u_B,u_B'$ are linear functions of the positions of two pins of $B$, and if $B$ has only one pin, the position of $u_B'$ is a linear function of those of $u_B$ and the pin. So the two linkages have the same configuration space, the same kinetic energy and the same rational first integrals. The numbers $d$ and the numbers of fixed joints also agree. The linear substitutions on each rigid body and their inverses are regular and identify the nonsingular kinetic loci, so the same proof applies to meromorphic functions. A body with no pin is an independent rigid part.
\end{proof}

\section{A question}
\begin{question}
For two degrees of freedom with several fixed joints, does the meromorphic exclusion hold outside a proper algebraic subset of the data, even with arbitrary rational potentials and closed rational magnetic forms?
\end{question}

\end{document}

%% file: manuscript-style.tex
\ifdefined\XeTeXversion\else\ifdefined\pdfoutput\pdfoutput=1\fi\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]